\documentclass[aap]{imsart}
\makeatletter\def\journal@name{}\makeatother 
\RequirePackage{cmap}
\input{glyphtounicode}\pdfgentounicode=1
\RequirePackage{amsthm,amsmath,amssymb,amsfonts,mathrsfs}
\RequirePackage[numbers]{natbib}
\RequirePackage{mathtools,booktabs,array,enumitem,adjustbox,graphicx,xcolor}
\RequirePackage[colorlinks,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\usepackage{adjustbox}
\usepackage{multirow}
\startlocaldefs
\setpkgattr{title}{case}{} 
\setpkgattr{author}{size}{\normalsize\upshape}
\def\fnms@size#1{#1}\def\snm@size#1{#1} 
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Rs}{\mathcal R^{\mathrm{sim}}_n}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Po}{\mathrm{Po}}
\newcommand{\bn}{\tbinom{n}{2}}
\numberwithin{equation}{section}
\endlocaldefs

\begin{document}

\setpkgattr{author}{prefix}{}
\begin{frontmatter}
\title{Sharp minimax thresholds for testing the dimension of random geometric graphs}
\runtitle{Minimax thresholds for testing the dimension of RGG}

\begin{aug}
\author[A]{\fnms{Mingao}~\snm{Yuan}\ead[label=e1]{myuan2@utep.edu}}
\address[A]{Department of Mathematical Sciences, The University of Texas at El Paso, El Paso, Texas 79968, USA, \printead{e1}}
\end{aug}

\begin{abstract}
We study the problem of testing the latent dimension of a random geometric graph, in which $n$ vertices are independently and uniformly distributed on a torus and two vertices are connected if their $\ell_\infty$ distance is less than a connection radius $r_n$. We test the null hypothesis that the torus dimension is $m_0$ against the alternative that it is $m_1>m_0$. We derive sharp detection thresholds at which the minimax risk converges to $0$ or $1$, for both known and unknown connection radii. When $r_n$ is known, the minimax risk tends to $0$ if and only if $n^2r_n^{m_0}\gg1$, tends to $1$ if and only if $n^2r_n^{m_0}\ll1$, and remains bounded away from $0$ and $1$ if and only if $n^2r_n^{m_0}\asymp1$. When $r_n$ is unknown, the same three regimes hold with $n^3r_n^{2m_0}$ in place of $n^2r_n^{m_0}$. These results reveal a statistical gap between the oracle threshold $n^{2}r_n^{m_0}$ and the unknown-radius threshold $n^{3}r_n^{2m_0}$: if $n^{-2}\ll r_n^{m_0}\ll n^{-3/2}$, the dimension is testable when $r_n$ is known but not when it is unknown, reflecting the price of not knowing $r_n$. Finally, we show that the same thresholds hold for the composite testing problem, in which the null hypothesis states that the latent dimension is at most $m_0$ and the alternative states that it exceeds $m_0$.
\end{abstract}



\end{frontmatter}

\section{Introduction}\label{sec:intro}

In recent years, networks have emerged as an important area of study, with broad applications across the social, biological, and physical sciences \cite{New03,BS09,BMBL09,HRP08,KRHP09}. In many such networks, nodes are located in physical space, and connections occur more frequently between spatially proximate pairs \cite{HRP08,BS18,DGP18,DD23}. The random geometric graph (RGG) is the basic model of this kind. Its nodes are placed at random in a metric space, and two nodes are connected if and only if their distance is smaller than a connection radius \cite{Gil61,Penrose03,DD23}. Because the edges are determined by the node positions, they are dependent, and the geometry produces networks with a rich dependence structure and realistic features such as high clustering, degree assortativity, and the small-world property \cite{WS98,DC02,BB17}. RGGs have therefore attracted substantial interest from both theoretical and applied perspectives \cite{HRP08,KRHP09,ABS21,GMPS23,GRK05,Bet20,YY26,Yuan26}.

The dimension of the latent space is a basic but unobserved feature of an RGG, and it determines important properties of the graph. For example, a higher dimension yields a lower clustering coefficient \cite{DC02} and higher Shannon entropy \cite{VCB26}. Furthermore, in the high-dimensional regime, an RGG converges in total variation distance to an Erd\H{o}s--R\'enyi graph, in which edges occur independently \cite{BDER16,BB24}. In applications, the dimension is unknown and is typically treated as a tuning parameter that is chosen heuristically. For example, \cite{HRP08} fit RGGs with dimensions $2$, $3$ and $4$ to protein--protein interaction networks, whereas \cite{KRHP09} used dimension $5$. Formal estimation of, and inference on, the dimension is therefore an important problem.

Recently, Atamanchuk, Devroye, and Lugosi \cite{ADL24} have constructed several consistent estimators of the dimension of a random geometric graph in $m$-dimensional Euclidean space. Beyond estimation, one is often interested in testing hypotheses about the dimension, for example whether the dimension is at most a given value, as is empirically observed for many real-world networks \cite{HRP08,KRHP09}, or whether it equals a given value. Hypothesis testing for random graphs is a classical line of research. For Erd\H{o}s--R\'enyi graphs and related models, existing work includes testing for communities \cite{AV14,VA15,GL17,JKL21,YS22,YLFS22}, goodness-of-fit testing for block models \cite{Lei16,JKTW25}, and testing the correlation between random graphs \cite{WXY23,MWXY24}. For random geometric graphs, tests have been developed for the presence of high-dimensional geometry \cite{BDER16,BB24}, and for detecting a botnet \cite{Bet20}. Within this line of work, Yuan and Yu \cite{YY26} have proposed the first hypothesis tests for the null hypotheses that the dimension equals, or is at most, a prespecified value, together with sequential methods for estimating the dimension. These results provide tests and estimators with performance guarantees, but they do not determine for which radii testing is possible at all, nor whether the proposed tests are optimal.

In this paper, we study the problem of testing the dimension of an RGG from the minimax perspective, a standard framework for sharp detection boundaries \cite{IS03,Tsy09}. Sharp detection boundaries of this kind have been established for a range of testing problems \cite{AV14,VA15,BDER16,BB24,MWXY24}. In particular, the minimax framework has been used for community detection in random graphs \cite{AV14,VA15}. We refer to \cite{GM21} for a review of other minimax results in network analysis. Within this framework, we establish \emph{sharp necessary and sufficient conditions} on the radius under which one dimension can be distinguished from another, for both known and unknown radius.

Formally, $n$ vertices are distributed independently and uniformly on the torus $\T^m=[0,1]^m$ with opposite faces identified, and two vertices are adjacent if their toroidal $\ell_\infty$ distance is smaller than a connection radius $r_n$ (Definition~\ref{def:rgg}); let $\G_{n,r_n}(m)$ denote the resulting random graph. Given an observed graph $A\sim\G_{n,r_n}(m)$ with unknown dimension $m$, and two fixed candidate dimensions $m_0<m_1$, we test the null hypothesis $H_0:A\sim\G_{n,r_n}(m_0)$, that the latent dimension is $m_0$, against the alternative $H_1:A\sim\G_{n,r_n'}(m_1)$, that it is $m_1$, where $r_n'=r_n$ in Cases~1 and~2 below and $r_n'=\frac12(2r_n)^{m_0/m_1}$ in Case~3. The assumption $m_0<m_1$ entails no loss of generality: the risk is the sum of the two error probabilities, so it is unchanged when the roles of $m_0$ and $m_1$ are interchanged.

We consider three cases, which differ in what is known about the radius. In Case~1, $r_n'=r_n$ and the radius is known, so the dimension is the only difference between $H_0$ and $H_1$. This is the oracle setting, the most favorable one for testing the dimension. It characterizes the intrinsic difficulty of the problem and provides a benchmark against which practical tests can be compared. Oracle formulations of this kind are standard in the testing literature for random graphs; see, for example, \cite{AV14,VA15}.

In practice, however, the radius is rarely known, and there are two natural ways to model this \cite{AV14}. The first keeps the hypotheses of Case~1 and treats $r_n$ as a nuisance parameter, so that both hypotheses are composite. This is Case~2: $r_n'=r_n$ and the radius is unknown, but it is known to lie in an interval $[\rho_n,r_0]$, where $\rho_n$ and the constant $r_0<\frac12$ are known. It is the most direct description of the practical problem, in which the radius is unknown and the graphs under $H_0$ and $H_1$ share the same radius.

The second way matches the edge probabilities of the two hypotheses. This is Case~3, which represents the least favorable regime, in which the connection radii are unknown and may differ across hypotheses. Specifically, we consider the alternative hypothesis $H_1$ with $r_n'=\frac12(2r_n)^{m_0/m_1}$. Under this parameterization, the edge probabilities under $H_0$ and $H_1$ coincide, that is, $(2r_n)^{m_0}=(2r_n')^{m_1}$. Consequently, the edge density has no discriminatory power: the latent dimension is the only distinguishing feature, and a test must rely on higher-order structural properties of the graph. This formulation parallels the dense subgraph detection framework of \cite{AV14} with an unknown baseline edge probability, in which both hypotheses share the same edge density and differ solely in the presence of a planted dense subgraph. Cases~2 and~3 capture the difficulty of testing the dimension when the radius is unknown, the setting that arises in practice.

Moreover, we consider composite hypotheses on the dimension. This is motivated by the fact that real-world networks typically have a small intrinsic dimension \cite{HRP08}, so that one is often interested in whether the latent dimension is at most a given value rather than in a comparison of two specific dimensions. Specifically, we test the null hypothesis $H_0:A\sim\G_{n,r_n}(m)$ for some $m\le m_0$, that the latent dimension is at most $m_0$, against the alternative $H_1:A\sim\G_{n,r_n'}(m)$ for some $m_0<m\le M_0$, that the latent dimension is greater than $m_0$ and at most $M_0$. Here, $M_0<\infty$ is a given constant. We study the composite versions of the three cases above.

We derive sharp thresholds on the connection radius at which the minimax risk tends to $0$, tends to $1$, or remains bounded away from both $0$ and $1$. Here, a test $\phi$ is a function of the adjacency matrix $A$ with values in $\{0,1\}$, where $\phi=1$ means that $H_0$ is rejected. The risk of $\phi$ is the sum of its worst-case type~I error and its worst-case type~II error, and the minimax risk is the infimum of the risk over all tests. As is common in testing problems for random graphs, the sufficiency part, which states that the minimax risk tends to $0$ above the threshold, is the easier one. It is proved by constructing explicit tests based on subgraph counts: the numbers of edges, triangles and induced stars. Edge and triangle counts are standard statistics for testing and estimation in random graphs. Induced stars, in contrast, are particularly well suited to random geometric graphs, because the geometry limits their size: an induced star in an $m$-dimensional random geometric graph has at most $2^m$ leaves, since a ball of radius $r_n$ in the $\ell_\infty$ metric contains at most $2^m$ points that are pairwise at distance at least $r_n$ (Lemma~\ref{lem:star}(i)). This fact makes induced stars a useful tool for studying random geometric graphs \cite{Yuan26}.

The main difficulty lies in the necessity part: below the threshold, the minimax risk must be shown to tend to $1$, or to stay bounded away from $0$. As is standard, we obtain such lower bounds by reducing the composite problem to a pair of simple hypotheses via Le~Cam's method \cite{LeCam86}. For a simple pair, the minimax risk equals one minus the total variation distance between the two laws of the graph, so the task is to control this distance. The classical route is the likelihood ratio, but the edges are all functions of the same set of latent vertex positions, so the likelihood is an intractable integral over these positions. Our approach avoids the likelihood and relies on a structural fact: by translation invariance of the torus, the edges are \emph{pairwise independent}, each with probability exactly $(2r_n)^m$ (Proposition~\ref{prop:edge} in Section~\ref{sec:prelim}). Hence the number of edges has an explicit mean and variance, and the Chen--Stein method with exact dependency neighbourhoods yields the lower bounds, including those in the critical window.

Our main results are summarized in Table~\ref{tab:summary}. In the table, $\mathcal R^{\mathrm{sim}}_n$, $\mathcal R^{\mathrm{int}}_n$ and $\mathcal R^{\mathrm{mat}}_n$ denote the minimax risks for Cases~1, 2 and~3 with simple hypotheses. For a known radius (Case~1, Theorem~\ref{thm:simple}), the minimax risk $\mathcal R^{\mathrm{sim}}_n$ tends to $0$ if and only if $n^2r_n^{m_0}\gg1$ and tends to $1$ if and only if $n^2r_n^{m_0}\ll1$, and it is bounded away from both $0$ and $1$ if and only if $n^2r_n^{m_0}\asymp1$. When the unknown radius lies in a known interval $[\rho_n,r_0]$ (Case~2, Theorem~\ref{thm:interval}), the minimax risk $\mathcal R^{\mathrm{int}}_n$ exhibits the same three regimes, with the threshold $n^3\rho_n^{2m_0}$. For density-matched hypotheses with an unknown radius (Case~3, Theorem~\ref{thm:unknown}), the minimax risk $\mathcal R^{\mathrm{mat}}_n$ also exhibits these regimes, with the threshold $n^3r_n^{2m_0}$. Finally, for the composite hypotheses, the same thresholds as in Table~\ref{tab:summary} hold, with the minimax risks replaced by the corresponding composite minimax risks. Each of the three thresholds is that of the boundary pair $(m_0,m_0+1)$: $n^2r_n^{m_0}$ for a known radius, $n^3\rho_n^{2m_0}$ for a radius in $[\rho_n,r_0]$, and $n^3r_n^{2m_0}$ for density-matched pairs.

For sparse graphs with $r_n=o(1)$, these thresholds reveal a gap between the oracle setting and the setting with an unknown radius. With a known radius, the minimax risk tends to $0$ as soon as $n^2r_n^{m_0}\gg1$, whereas with an unknown radius this requires the stronger conditions $n^3\rho_n^{2m_0}\gg1$ in Case~2 and $n^3r_n^{2m_0}\gg1$ in Case~3. In terms of the edge probability, the critical order rises from $n^{-2}$ to $n^{-3/2}$, a polynomial factor of $n^{1/2}$ that reflects the price of not knowing the radius. Precisely, if $n^{-2}\ll r_n^{m_0}\ll n^{-3/2}$, the dimension is testable when the radius is known but not when it is unknown. For dense graphs, in particular when $r_n$ is constant, both thresholds are exceeded and there is no gap.

\begin{table}[h]
\centering
\caption{Sharp thresholds for simple hypotheses. Here $c\in(0,1/2)$ is a constant. The same thresholds hold for the composite hypotheses, with the corresponding composite risks.}\label{tab:summary}
\renewcommand{\arraystretch}{1.8}
\small
\setlength{\tabcolsep}{26pt}
\begin{tabular}{@{}lcc@{}}
\toprule
Hypotheses & Regime & Minimax risk \\
\midrule
\multirow{3}{*}{Case 1 (known radius)} & $n^2r_n^{m_0}\gg1$ & $\mathcal R^{\mathrm{sim}}_n\to0$ \\
 & $n^2r_n^{m_0}\asymp1$ & $c\le\mathcal R^{\mathrm{sim}}_n\le1-c$ \\
 & $n^2r_n^{m_0}\ll1$ & $\mathcal R^{\mathrm{sim}}_n\to1$ \\
\midrule
\multirow{3}{*}{Case 2 (radius in $[\rho_n,r_0]$)} & $n^3\rho_n^{2m_0}\gg1$ & $\mathcal R^{\mathrm{int}}_n\to0$ \\
 & $n^3\rho_n^{2m_0}\asymp1$ & $c\le\mathcal R^{\mathrm{int}}_n\le1-c$ \\
 & $n^3\rho_n^{2m_0}\ll1$ & $\mathcal R^{\mathrm{int}}_n\to1$ \\
\midrule
\multirow{3}{*}{Case 3 (density-matched)} & $n^3r_n^{2m_0}\gg1$ & $\mathcal R^{\mathrm{mat}}_n\to0$ \\
 & $n^3r_n^{2m_0}\asymp1$ & $c\le\mathcal R^{\mathrm{mat}}_n\le1-c$ \\
 & $n^3r_n^{2m_0}\ll1$ & $\mathcal R^{\mathrm{mat}}_n\to1$ \\
\bottomrule
\end{tabular}
\end{table}

The rest of the paper is organized as follows. Section~\ref{sec:models} introduces the model, the hypotheses and the minimax risk. Section~\ref{sec:results} treats the case of a known radius, Section~\ref{sec:unknown} the case of an unknown radius, and Section~\ref{sec:composite-results} composite hypotheses on the dimension. The proofs are given in Section~\ref{sec:proofs}.

\section{Models and hypotheses}\label{sec:models}

\subsection{Notation}\label{sec:notation}

Throughout, $\T^m=[0,1]^m$ is the unit cube with opposite faces identified, that is, $\T^m=(\mathbb R/\mathbb Z)^m$. For $s,t\in\mathbb R/\mathbb Z$ let
\begin{equation*}
\rho(s,t)=\min\bigl\{|s-t|,\;1-|s-t|\bigr\}
\end{equation*}
be the distance on the circle, computed from representatives in $[0,1)$. The torus is equipped with the toroidal $\ell_\infty$ distance
\begin{equation*}
d(x,y)=\max_{1\le l\le m}\rho(x_l,y_l),\qquad x,y\in\T^m .
\end{equation*}
All limits are as $n\to\infty$. For positive sequences $a_n$ and $b_n$ we use the following asymptotic notation: $a_n\ll b_n$ (equivalently $b_n\gg a_n$, or $a_n=o(b_n)$) if $a_n/b_n\to0$, and $a_n\asymp b_n$ if $c\,b_n\le a_n\le C\,b_n$ for constants $0<c\le C$. In particular, $a_n\gg1$ means $a_n\to\infty$, $a_n\ll1$ means $a_n\to0$, and $a_n\asymp1$ means that $a_n$ is bounded above and away from $0$. Further, $\1\{\cdot\}$ is the indicator function and $\lfloor x\rfloor$ is the largest integer not exceeding $x$. The Poisson law with mean $\lambda\ge0$ is $\Po(\lambda)$, with $\Po(0)$ the point mass at $0$.

\subsection{The random geometric graph}\label{sec:model}

\begin{definition}[Random geometric graph]\label{def:rgg}
Let $m\ge1$, $n\ge2$ and $0<r_n<1/2$. Let $X_1,\dots,X_n$ be i.i.d.\ uniform on $[0,1]^m$, regarded as points of $\T^m$. The random geometric graph $\G_{n,r_n}(m)$ has adjacency matrix $A_{ii}=0$ and, for $i\ne j$,
\begin{equation*}
A_{ij}=\1\bigl\{d(X_i,X_j)<r_n\bigr\}.
\end{equation*}
\end{definition}

The graph in Definition~\ref{def:rgg} is a hard random geometric graph on the torus \cite{DD23,BB24,YY26}. Two features of this model matter for what follows. The first is translation invariance. Because distances are measured on the torus, every vertex has the same neighbourhood, a cube of volume $(2r_n)^m$, wherever it sits. Every pair of vertices is therefore adjacent with probability exactly $(2r_n)^m$, and the expected degree is about $n(2r_n)^m$. The second feature is dependence. Any two edges are independent (Proposition~\ref{prop:edge}), but three edges are not: two neighbours of a vertex lie close to each other, so they are adjacent with a probability that does not tend to $0$ with $r_n$ (it equals $(3/4)^m$ for $r_n\le1/3$; Lemma~\ref{lem:triangle}), whereas in an Erd\H{o}s--R\'enyi graph with the same edge probability it equals $(2r_n)^m$. The two parameters thus play different roles: the radius determines the number of edges, and the dimension determines how the edges cluster.

Throughout the paper, we assume that the radius is bounded away from the dense end,
\begin{equation}\label{eq:r0}
0<r_n\le r_0<\frac12\quad\text{for a constant }r_0 .
\end{equation}
As $r_n$ approaches $\frac12$, the graph approaches the complete graph, and no inference about the dimension is possible. A condition of this type, which excludes the complete graph, is common in testing problems for random graphs \cite{AV14}.

\subsection{Tests, risk and minimax risk}\label{sec:risk}

Let $\A_n$ denote the finite set of symmetric $n\times n$ matrices with entries in $\{0,1\}$ and zero diagonal, so that the adjacency matrix $A$ is a random element of $\A_n$. We write $\varnothing\in\A_n$ for the empty graph, that is, the zero matrix. Let $\{\PP_\theta:\theta\in\Theta\}$ be a family of probability laws on $\A_n$ indexed by a parameter $\theta$, and let $\Theta_0,\Theta_1\subset\Theta$ be disjoint. We consider the hypotheses
\[
H_0:A\sim \PP_\theta\ \text{for some }\theta\in\Theta_0\qquad\text{versus}\qquad H_1:A\sim \PP_\theta\ \text{for some }\theta\in\Theta_1.
\]
A \emph{test} is a map $\phi:\A_n\to\{0,1\}$, where $\phi(A)=1$ means that $H_0$ is rejected. The \emph{risk} of $\phi$ is the sum of its worst-case type I and type II errors,
\begin{equation*}
\mathcal R(\phi;\Theta_0,\Theta_1)=\sup_{\theta\in\Theta_0}\PP_\theta(\phi=1)+\sup_{\theta\in\Theta_1}\PP_\theta(\phi=0),
\end{equation*}
and the \emph{minimax risk} is the smallest risk attained by a test,
\begin{equation*}
\mathcal R(\Theta_0,\Theta_1)=\inf_\phi \mathcal R(\phi;\Theta_0,\Theta_1).
\end{equation*}
The minimax risk never exceeds $1$, since the constant tests $\phi\equiv0$ and $\phi\equiv1$ both have risk $1$.

A test is called \emph{powerful} if its risk tends to $0$ and \emph{powerless} if its risk tends to $1$. A minimax risk tending to $0$ therefore means that a powerful test exists, whereas a minimax risk tending to $1$ means that every test is powerless: no test is asymptotically better than ignoring the data. If the minimax risk is bounded below by a constant $c>0$ for all large $n$, then no test is powerful.

\subsection{The three testing problems}\label{sec:problems}

Let $m_0$ and $m_1$ be fixed positive integers. Throughout the paper, we assume $m_0<m_1$ without loss of generality, since the risk is the sum of the two error probabilities and thus remains unchanged when $m_0$ and $m_1$ are swapped. We consider three hypothesis testing problems about the dimension, which differ in what is known about the radius. Only the graph $A\sim\G_{n,r_n}(m)$ is observed, not the positions of the vertices, and $\PP_{m,r_n}$ denotes the law of $A$ under $\G_{n,r_n}(m)$.

\subsubsection{Case 1: known radius}\label{sec:known}

Let $r_n$ be a known sequence. We test
\begin{equation}\label{eq:hypK}
H_0:A\sim\G_{n,r_n}(m_0)\quad\text{versus}\quad H_1:A\sim\G_{n,r_n}(m_1).
\end{equation}
Under $H_0$ the graph has dimension $m_0$, and under $H_1$ it has dimension $m_1$. Both models have the same radius, so the hypotheses differ only in the dimension. Since the radius $r_n$ is known a priori, this is the most favourable setting for testing, similar to detection problems in Erd\H{o}s--R\'enyi graphs with a known edge density \cite{AV14,VA15}.

A test $\phi$ rejects $H_0$ if $\phi=1$. The risk of the test $\phi$ is
\begin{equation}\label{eq:riskK}
\mathcal R^{\mathrm{sim}}_n(\phi)=\PP_{m_0,r_n}(\phi=1)+\PP_{m_1,r_n}(\phi=0),
\end{equation}
which is the sum of the type~I error and the type~II error. The minimax risk is the infimum of the risk over all tests, that is,
\begin{equation}\label{eq:minimaxK}
\mathcal R^{\mathrm{sim}}_n=\inf_\phi\mathcal R^{\mathrm{sim}}_n(\phi).
\end{equation}
The superscript ``sim'' indicates that both hypotheses are simple.

\subsubsection{Case 2: unknown radius in a known interval}\label{sec:unknownI}

We assume that the radius is unknown but lies in a known interval $[\rho_n,r_0]$, where $\rho_n\in(0,r_0]$ and $r_0<1/2$ are given. The hypotheses are 
\begin{equation}\label{eq:hypU}
H_0:A\sim\G_{n,r_n}(m_0)\quad\text{versus}\quad H_1:A\sim\G_{n,r_n}(m_1),\qquad r_n\in[\rho_n,r_0]\ \text{unknown}.
\end{equation}
The hypotheses are the same as in Case 1. What changes is the role of the radius: it is a nuisance parameter that is not available to the statistician.

The interval $[\rho_n,r_0]$ is the natural way to formalize partial knowledge of the radius. A single unknown sequence $r_n$ does not lead to a meaningful threshold: a test may depend on $n$, so it can be tuned to any one sequence, and the minimax risk over all tests is then governed by the known-radius problem of Case 1. A threshold is only well defined for a class of radii that the test cannot resolve, and the lower endpoint $\rho_n$ controls the difficulty of that class: the smaller $\rho_n$ is, the sparser the graphs that must be handled and the harder the problem (Theorem~\ref{thm:interval}). In applications $\rho_n$ expresses what an analyst typically knows, namely a lower bound on the expected degree $n(2r_n)^m$ of the observed network. The upper endpoint $r_0<1/2$ excludes the dense end of the range, where the graph is nearly complete; this regime is not covered by our analysis. If $\rho_n=r_n$, the radius is known and the problem reduces to Case 1.

The risk should be evaluated uniformly over all radii in $[\rho_n,r_0]$. A test must be \emph{radius-free}: it may depend on $A$, $m_0$, $m_1$, $\rho_n$ and $r_0$, but not on $r_n$. The risk of a test $\phi$ (reject $H_0$ if $\phi=1$) is the sum of its worst-case type I error and its worst-case type II error over the class of radii,
\begin{equation}\label{eq:riskU}
\mathcal R^{\mathrm{int}}_n(\phi)=\sup_{r_n\in[\rho_n,r_0]}\PP_{m_0,r_n}(\phi=1)+\sup_{r_n\in[\rho_n,r_0]}\PP_{m_1,r_n}(\phi=0),
\end{equation}
and the minimax risk is the infimum of this risk over all tests,
\begin{equation}\label{eq:minimaxU}
\mathcal R^{\mathrm{int}}_n=\inf_\phi\mathcal R^{\mathrm{int}}_n(\phi).
\end{equation}
The superscript ``int'' refers to the interval of radii.

Instead of taking the two suprema separately, one may also consider the risk in which the same radius is used under both hypotheses,
\[
\widetilde{\mathcal R}^{\mathrm{int}}_n(\phi)=\sup_{r\in[\rho_n,r_0]}\bigl\{\PP_{m_0,r}(\phi=1)+\PP_{m_1,r}(\phi=0)\bigr\}.
\]
The two risks are comparable up to a factor of $2$, in the sense that
\[
\tfrac12\mathcal R^{\mathrm{int}}_n(\phi)\le\widetilde{\mathcal R}^{\mathrm{int}}_n(\phi)\le\mathcal R^{\mathrm{int}}_n(\phi).
\]
Indeed, write $\alpha(r)=\PP_{m_0,r}(\phi=1)$ and $\beta(r)=\PP_{m_1,r}(\phi=0)$. Then
\[
\sup_r\{\alpha(r)+\beta(r)\}\le\sup_r\alpha(r)+\sup_r\beta(r)=\mathcal R^{\mathrm{int}}_n(\phi),
\]
and, since $\alpha(r)+\beta(r)\ge\max\{\alpha(r),\beta(r)\}$,
\[
\sup_r\{\alpha(r)+\beta(r)\}\ge\max\Bigl\{\sup_r\alpha(r),\sup_r\beta(r)\Bigr\}\ge\tfrac12\Bigl(\sup_r\alpha(r)+\sup_r\beta(r)\Bigr).
\]
Consequently, the minimax risk $\mathcal R^{\mathrm{int}}_n$ tends to $0$ if and only if the corresponding minimax risk for $\widetilde{\mathcal R}^{\mathrm{int}}_n$ tends to $0$, and one is bounded away from $0$ if and only if the other is. Hence a sharp threshold at which one risk tends to $0$ is also a sharp threshold for the other. We work with $\mathcal R^{\mathrm{int}}_n(\phi)$ for analytical convenience in our proofs, as well as because it also yields the sharp threshold at which the minimax risk tends to $1$.

\subsubsection{Case 3: unknown radius with density-matched hypotheses}\label{sec:matchedpb}

In this case, we treat the radius as unknown but allow the radii under the two hypotheses to differ: the radius under $H_1$ is determined by the radius under $H_0$ through the matching of edge probabilities. This is analogous to the setting of dense subgraph detection with an unknown edge probability \cite{AV14}.

Two vertices of $\G_{n,r_n}(m)$ are adjacent with probability $(2r_n)^m$. Fix $r_n\in(0,r_0]$ and set $r_n'=\frac12(2r_n)^{m_0/m_1}$, so that $(2r_n')^{m_1}=(2r_n)^{m_0}$. Under this choice, $\G_{n,r_n}(m_0)$ and $\G_{n,r_n'}(m_1)$ have the same edge density, so the edge density carries no information for distinguishing them. This leads to the density-matched testing problem
\begin{equation}\label{eq:hypI}
H_0:A\sim\G_{n,r_n}(m_0)\quad\text{versus}\quad H_1:A\sim\G_{n,r_n'}(m_1).
\end{equation}

The risk of a test $\phi$ (reject $H_0$ if $\phi=1$) is the sum of its two errors for this single pair, with no supremum over radii,
\begin{equation}\label{eq:riskI}
\mathcal R^{\mathrm{mat}}_n(\phi)=\PP_{m_0,r_n}(\phi=1)+\PP_{m_1,r_n'}(\phi=0),
\end{equation}
and the minimax risk is the infimum of this risk over all tests,
\begin{equation}\label{eq:minimaxI}
\mathcal R^{\mathrm{mat}}_n=\inf_\phi\mathcal R^{\mathrm{mat}}_n(\phi).
\end{equation}
The superscript ``mat'' refers to the matched pair.

\subsubsection{Composite hypotheses on the dimension}\label{sec:composite}

Each of the three problems also has a composite version, in which the hypotheses only specify whether the dimension is at most or greater than a prespecified value $m_0$. This formulation is motivated by the observation that real-world networks typically have a low intrinsic dimension \cite{HRP08}. In practice, one therefore wishes to decide whether a network has dimension at most a given value $m_0$, without specifying the dimension exactly.

Fix integers $m_0\ge1$ and $M_0>m_0$, and put
\[
\mathcal M_0=\{1,\dots,m_0\},\qquad \mathcal M_1=\{m\in\mathbb N:\ m_0<m\le M_0\}.
\]
We test
\begin{equation}\label{eq:hypcomp}
H_0:A\sim\G_{n,r_n}(m)\,\text{for some }m\in\mathcal M_0\quad\text{versus}\quad H_1:A\sim\G_{n,r_n'}(m_1)\,\text{for some }m_1\in\mathcal M_1,
\end{equation}
that is, dimension at most $m_0$ against dimension larger than $m_0$ and at most $M_0$. The simple problems are the special case $\mathcal M_0=\{m_0\}$ and $\mathcal M_1=\{m_1\}$. We consider the composite versions of the three cases of the simple problem, which differ in the radii $r_n$ and $r_n'$ under the two hypotheses and in what is known about them. The three cases and the risks of a test $\phi$ (reject $H_0$ if $\phi=1$) are as follows.
\begin{itemize}
\item \emph{Case 1 (known radius):} $r_n'=r_n$, and the radius is known. The risk in this case is
\begin{equation}\label{eq:riskcK}
\mathcal R^{\mathrm{sim}}_n(\phi;\mathcal M_0,\mathcal M_1)=\sup_{m\in\mathcal M_0}\PP_{m,r_n}(\phi=1)+\sup_{m_1\in\mathcal M_1}\PP_{m_1,r_n}(\phi=0).
\end{equation}
\item \emph{Case 2 (unknown radius in an interval):} $r_n'=r_n\in[\rho_n,r_0]$, and the radius is unknown. The risk in this case is
\begin{equation}\label{eq:riskcU}
\mathcal R^{\mathrm{int}}_n(\phi;\mathcal M_0,\mathcal M_1)=\sup_{\substack{m\in\mathcal M_0,\\ r_n\in[\rho_n,r_0]}}\PP_{m,r_n}(\phi=1)+\sup_{\substack{m_1\in\mathcal M_1,\\ r_n\in[\rho_n,r_0]}}\PP_{m_1,r_n}(\phi=0).
\end{equation}
\item \emph{Case 3 (density-matched pairs):} for $m\in\mathcal M_0$ and $m_1\in\mathcal M_1$, let $r_n'=\frac12(2r_n)^{m/m_1}$; the radius $r_n$ is unknown. The risk in this case is
\begin{equation}\label{eq:riskcI}
\mathcal R^{\mathrm{mat}}_n(\phi;\mathcal M_0,\mathcal M_1)=\sup_{\substack{m\in\mathcal M_0,\\ m_1\in\mathcal M_1}}\bigl[\PP_{m,r_n}(\phi=1)+\PP_{m_1,r_n'}(\phi=0)\bigr].
\end{equation}
\end{itemize}
In Case 3, the supremum is over pairs because each pair is a simple density-matched problem, and no test can do better on the composite problem than on its hardest pair. The hardest pair is the boundary pair $(m,m_1)=(m_0,m_0+1)$; the other pairs have larger edge probability and are easier.

The minimax risks are the infima of these risks over tests,
\begin{equation}\label{eq:minimaxcK}
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)=\inf_\phi\mathcal R^{\mathrm{sim}}_n(\phi;\mathcal M_0,\mathcal M_1),
\end{equation}
\begin{equation}\label{eq:minimaxcU}
\mathcal R^{\mathrm{int}}_n(\mathcal M_0,\mathcal M_1)=\inf_\phi\mathcal R^{\mathrm{int}}_n(\phi;\mathcal M_0,\mathcal M_1),
\end{equation}
\begin{equation}\label{eq:minimaxcI}
\mathcal R^{\mathrm{mat}}_n(\mathcal M_0,\mathcal M_1)=\inf_\phi\mathcal R^{\mathrm{mat}}_n(\phi;\mathcal M_0,\mathcal M_1),
\end{equation}
and for $\mathcal M_0=\{m_0\}$, $\mathcal M_1=\{m_1\}$ they reduce to the minimax risks \eqref{eq:minimaxK}, \eqref{eq:minimaxU} and \eqref{eq:minimaxI} of Cases 1, 2 and 3.

\section{Testing with a known radius}\label{sec:results}

In this section we consider the hypotheses \eqref{eq:hypK} of Case~1 (Section~\ref{sec:known}). The radius $r_n$ is known and common to both hypotheses. This is the oracle setting, the most favourable one for testing, and it provides the benchmark against which the unknown-radius problem of Section~\ref{sec:unknown} is measured. The risk $\Rs(\phi)$ of a test $\phi$ is defined in \eqref{eq:riskK}, and the minimax risk $\Rs$ in \eqref{eq:minimaxK}.

\begin{theorem}[Simple testing]\label{thm:simple}
Consider the hypotheses \eqref{eq:hypK} with known $r_n$, and assume \eqref{eq:r0}. Then:
\begin{enumerate}
\item[(i)] There is a positive constant $C=C(m_0,m_1,r_0)$ such that, for every $n\ge2$, the minimax risk $\Rs$ is bounded by
\[
\max\bigl\{1-Cn^2r_n^{m_0},\,0\bigr\}\le\Rs \le\min\Bigl\{\frac{C}{n^2r_n^{m_0}},\,1\Bigr\}.
\]
\item[(ii)] If $L_1\le n^2r_n^{m_0}\le L_2$ for constants $L_1,L_2>0$, then there exist $c\in(0,1/2)$ and $n_0$, depending only on $(m_0,m_1,r_0,L_1,L_2)$, such that for all $n\ge n_0$ the minimax risk satisfies
\[
c\le\Rs\le1-c.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:simple} shows a sharp transition at $n^2r_n^{m_0}\asymp1$. Up to constants, this quantity is the expected number of edges of the graph with the smaller dimension $m_0$. By (i), the minimax risk $\Rs$ tends to $0$ if this expected number diverges, and it tends to $1$ if it vanishes. At the critical scale $n^2r_n^{m_0}\asymp1$, (ii) keeps the minimax risk away from both $0$ and $1$ for all large $n$, so, together with (i), these two conditions are also necessary. In summary,
\[
\mathcal R^{\mathrm{sim}}_n\to0\iff n^2r_n^{m_0}\gg1,\qquad \mathcal R^{\mathrm{sim}}_n\to1\iff n^2r_n^{m_0}\ll1.
\]
The threshold is governed by the denser of the two graphs $\G_{n,r_n}(m_0)$ and $\G_{n,r_n}(m_1)$. In the sparse regime, where $r_n=o(1)$, the graph with the larger dimension $m_1$ has fewer edges, by the factor $(2r_n)^{m_1-m_0}\to0$, and it cannot be distinguished from the denser graph unless the latter already has a diverging number of edges.

The threshold in Theorem~\ref{thm:simple} is attained by an \emph{oracle} test, namely the edge-density test, which compares the edge density $\hat p=\binom n2^{-1}\sum_{i<j}A_{ij}$ with the edge probabilities $(2r_n)^{m_0}$ and $(2r_n)^{m_1}$. This test requires the radius $r_n$, so it is available only in Case~1. When $r_n$ is unknown, the edge density cannot be calibrated, and the threshold $n^2r_n^{m_0}\gg1$ may not be attainable. For comparison, the practical test of \cite{YY26} is based on the triangle-type statistic $D_n$ and is shown there to be asymptotically valid and powerful under the condition $nr_n^{m_1}\gg1$, that is, when the expected degree tends to infinity under both hypotheses. This is far from the threshold $n^2r_n^{m_0}\gg1$, which only requires the denser graph to have an unbounded expected number of edges. The following sections study whether the oracle threshold can be attained without knowledge of $r_n$.

\section{Testing with an unknown radius}\label{sec:unknown}

In this section, we treat the two formulations with an unknown radius, Cases~2 and~3. Case~2 (Section~\ref{sec:unknownI}) assumes that the same unknown radius lies in a class $[\rho_n,r_0]$ with a known lower bound $\rho_n$; its results are in Section~\ref{sec:interval}. Case~3 (Section~\ref{sec:matchedpb}) measures the difficulty on a density-matched pair of models, with results in Section~\ref{sec:matched}. Since the radius $r_n$ is unknown, the tests cannot depend on it. We therefore first introduce radius-free test statistics, which are shown in subsequent sections to attain the sharp thresholds for the minimax risk.

\emph{The ratio statistic.} Let $\hat p$ be the edge density, let $T$ be the number of triangles of the graph, $\hat t=T/\binom n3$ the triangle density, and
\[
\widehat Q=\frac{\hat t}{\hat p^{\,2}}\ \text{ if }\hat p>0,\qquad \widehat Q=0\ \text{ if }\hat p=0.
\]
Under the $\ell_\infty$ metric, for $r_n\le1/3$, the ratio of the triangle probability to the squared edge probability equals $(3/4)^m$ (Lemma~\ref{lem:triangle}), which does not depend on $r_n$. The statistic $\widehat Q$ is the empirical counterpart of this ratio. Hence $\widehat Q$ can be calibrated without knowledge of $r_n$, that is, it is radius-free.

\emph{Induced stars for large radii.} For $r_n>1/3$, the ratio above is no longer $(3/4)^m$; it depends jointly on $r_n$ and $m$, and therefore is not radius-free. For such radii the graph is dense, and the dimension is instead detected through induced stars. An \emph{induced star} $K_{1,s}$ is a vertex with $s$ pairwise non-adjacent neighbours. In $\G_{n,r_n}(m)$, no induced star has more than $2^m$ leaves. Hence, for any radius, an induced $K_{1,s}$ with $s=2^{m_0}+1$ certifies without error that the dimension exceeds $m_0$. Conversely, when the dimension is $m_1>m_0$ and the radius is bounded away from zero, such a star is found with probability exponentially close to one (Lemma~\ref{lem:star} in Section~\ref{sec:proofstar}).

\emph{The radius-free statistic $\phi^*$.}\label{sec:phistar} We combine the ratio statistic and the induced stars into one $\{0,1\}$-valued statistic $\phi^*$. Put $\bar r_0=\frac12(2r_0)^{m_0/m_1}$. Then $r_0<\bar r_0<\frac12$, and $r_n\le r_0$ implies $r_n'\le\bar r_0$, so both radii of the matched pair in \eqref{eq:hypI} lie in $(0,\bar r_0]$. Let $\hat p$ be the edge density and $\widehat Q$ the ratio statistic defined above, and set
\[
\tau=\Bigl(\frac34\Bigr)^{\frac{m_0+m_1}{2}},\qquad s=2^{m_0}+1,\qquad B=\Bigl\{\bar r_0\le\frac13\Bigr\}\cup\biggl\{\hat p<\frac12\Bigl(\frac23\Bigr)^{m_1}\biggr\}.
\]
Define
\begin{equation}\label{eq:phistar}
\phi^*=\1\{\widehat Q<\tau\}\,\1_B+\1\{\text{the graph contains an induced }K_{1,s}\}\,\1_{B^c}.
\end{equation}
Thus, if $\bar r_0\le1/3$ or the graph is sparse ($\hat p<\frac12(2/3)^{m_1}$), $\phi^*$ is the indicator that the ratio statistic $\widehat Q$ falls below $\tau$; otherwise it is the indicator that the graph contains an induced $K_{1,s}$. The statistic $\phi^*$ is computed from $A$, $m_0$, $m_1$ and $r_0$ only, and does not depend on $r_n$.

\emph{The radius-free statistic $\phi^{**}$.} For Case~2, where $r_n\in[\rho_n,r_0]$ with $\rho_n$ known, we strengthen $\phi^*$ by an additional sparsity check. Define
\[
\phi^{**}=\max\biggl\{\1\Bigl\{\hat p<\frac12(2\rho_n)^{m_0}\Bigr\},\ \phi^*\biggr\}.
\]
The statistic $\phi^{**}$ is computed from $A$, $m_0$, $m_1$, $\rho_n$ and $r_0$, and does not depend on $r_n$. The first term is motivated as follows. Every model $(m_0,r_n)$ with $r_n\ge\rho_n$ has edge probability $(2r_n)^{m_0}\ge(2\rho_n)^{m_0}$, so an edge density below $\frac12(2\rho_n)^{m_0}$ is incompatible with $H_0$.

\subsection{The same unknown radius in a known interval}\label{sec:interval}

We now treat the hypotheses \eqref{eq:hypU} of Case~2 (Section~\ref{sec:unknownI}). The same unknown radius $r_n\in[\rho_n,r_0]$ governs both hypotheses, where $r_0$ and $\rho_n\in(0,r_0]$ are known. The risk $\mathcal R^{\mathrm{int}}_n(\phi)$ of a test $\phi$ is given in \eqref{eq:riskU}, and the minimax risk $\mathcal R^{\mathrm{int}}_n$ in \eqref{eq:minimaxU}. The test $\phi^{**}$ rejects $H_0$ if $\phi^{**}=1$.

\begin{theorem}[Radius in an interval]\label{thm:interval}
Consider the hypotheses \eqref{eq:hypU}. Then the following hold.
\begin{enumerate}
\item[(i)] There is a positive constant $C=C(m_0,m_1,r_0)$ such that, for all $n\ge3$, the risk of $\phi^{**}$ satisfies
\[
\mathcal R^{\mathrm{int}}_n(\phi^{**})\le C\Bigl[\frac1{n^3\rho_n^{2m_0}}+\frac1{n^2\rho_n^{m_0}}\Bigr].
\]
\item[(ii)] Let $n_0=n_0(m_1,r_0)\ge3$ be the smallest integer with $n_0^3(2r_0)^{2m_1}>1$. For all $n\ge n_0$ and a positive constant $C=C(m_0)$, every test $\phi$ satisfies
\[
\mathcal R^{\mathrm{int}}_n(\phi)\ge1-C\bigl(n^3\rho_n^{2m_0}+n\rho_n^{m_0}\bigr).
\]
\item[(iii)] If $L_1\le n^3\rho_n^{2m_0}\le L_2$ for constants $L_1,L_2>0$, then there exist $c\in(0,1/2)$ and $n_0$, depending only on $(m_0,m_1,r_0,L_1,L_2)$, such that for all $n\ge n_0$ the minimax risk satisfies
\[
c\le\mathcal R^{\mathrm{int}}_n\le1-c.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:interval} shows a sharp transition at $n^3\rho_n^{2m_0}\asymp1$, which is determined by the smallest radius $\rho_n$ of the class. Since $n^2\rho_n^{m_0}=\sqrt{n\cdot n^3\rho_n^{2m_0}}$, part~(i) implies that the test $\phi^{**}$ has vanishing risk when $n^3\rho_n^{2m_0}$ diverges. Since $n\rho_n^{m_0}=\sqrt{n^{-1}\cdot n^3\rho_n^{2m_0}}$, part~(ii) implies that the minimax risk tends to $1$ when $n^3\rho_n^{2m_0}$ vanishes. By part~(iii), the minimax risk stays bounded away from both $0$ and $1$ at the critical scale $n^3\rho_n^{2m_0}\asymp1$. Hence
\[
\mathcal R^{\mathrm{int}}_n\to0\iff n^3\rho_n^{2m_0}\gg1,\qquad \mathcal R^{\mathrm{int}}_n\to1\iff n^3\rho_n^{2m_0}\ll1.
\]
A powerful test therefore exists if and only if $n^3\rho_n^{2m_0}\gg1$. The test $\phi^{**}$ attains this sharp threshold and is thus optimal. When $n^3\rho_n^{2m_0}\ll1$, every test is powerless, and when $n^3\rho_n^{2m_0}\asymp1$, no test is powerful.

\subsection{The density-matched pair}\label{sec:matched}

We now treat Case~3 with the hypotheses \eqref{eq:hypI}, where $r_n\in(0,r_0]$ is unknown and $r_n'=\frac12(2r_n)^{m_0/m_1}$ is the matched radius of the alternative. Since $r_n$ is unknown, a test may depend on $r_0$ but not on $r_n$. The risk and the minimax risk are given by \eqref{eq:riskI} and \eqref{eq:minimaxI}. We use the test based on the statistic $\phi^*$ of \eqref{eq:phistar}, which rejects $H_0$ if $\phi^*=1$.

\begin{theorem}[Simple testing, unknown radius]\label{thm:unknown}
Consider the hypotheses \eqref{eq:hypI} and assume \eqref{eq:r0}. Let $\bar r_0=\frac12(2r_0)^{m_0/m_1}$. Then:
\begin{enumerate}
\item[(i)] There is a positive constant $C=C(m_0,m_1,r_0)$ such that, for $n\ge3$ and every radius $r\in(0,\bar r_0]$,
\[
\PP_{m_0,r}(\phi^*=1)\le C\Bigl[\frac1{n^3r^{2m_0}}+\frac1{n^2r^{m_0}}\Bigr],
\]
\[
\PP_{m_1,r}(\phi^*=0)\le C\Bigl[\frac1{n^3r^{2m_1}}+\frac1{n^2r^{m_1}}\Bigr].
\]
\item[(ii)] There is a positive constant $C=C(m_0)$ such that, for $n\ge3$ and every test $\phi$,
\[
\mathcal R^{\mathrm{mat}}_n(\phi)\ge1-C\bigl(n^3r_n^{2m_0}+nr_n^{m_0}\bigr).
\]
\item[(iii)] If $L_1\le n^3r_n^{2m_0}\le L_2$ for constants $L_1,L_2>0$, then there exist $c\in(0,1/2)$ and $n_0$, depending only on $(m_0,m_1,L_1,L_2)$, such that for all $n\ge n_0$ the minimax risk satisfies
\[
c\le \mathcal R^{\mathrm{mat}}_n\le1-c.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:unknown} establishes that the phase transition occurs at $n^3r_n^{2m_0}\asymp1$, the scale at which triangles start to appear in the graph of dimension $m_0$. Applying (i) with $r=r_n$ under $H_0$ and with $r=r_n'$ under $H_1$ (both radii lie in $(0,\bar r_0]$), and noting that the two models share the edge probability $(2r_n)^{m_0}=(2r_n')^{m_1}$, we obtain
\[
\mathcal R^{\mathrm{mat}}_n(\phi^*)\le2C\Bigl[\frac1{n^3r_n^{2m_0}}+\frac1{n^2r_n^{m_0}}\Bigr].
\]
The identity $n^2r_n^{m_0}=\sqrt{n\cdot n^3r_n^{2m_0}}$ shows that both terms vanish as soon as $n^3r_n^{2m_0}\gg1$, so $\phi^*$ is powerful in that regime. In the opposite direction, $nr_n^{m_0}=\sqrt{n^{-1}\cdot n^3r_n^{2m_0}}$, so (ii) forces the minimax risk to tend to $1$ whenever $n^3r_n^{2m_0}\ll1$. At the critical scale $n^3r_n^{2m_0}\asymp1$, (iii) keeps the minimax risk away from both $0$ and $1$ for large $n$. Consequently,
\[
\mathcal R^{\mathrm{mat}}_n\to0\iff n^3r_n^{2m_0}\gg1,\qquad \mathcal R^{\mathrm{mat}}_n\to1\iff n^3r_n^{2m_0}\ll1.
\]
Thus a powerful test exists exactly when $n^3r_n^{2m_0}\gg1$, and $\phi^*$ achieves this sharp threshold and is therefore optimal. Below the threshold every test is powerless, and at the threshold no test is powerful.

\subsection{The price of not knowing the radius}\label{sec:price}

We compare the thresholds for a known and an unknown radius, obtained in Sections~\ref{sec:results}, \ref{sec:interval} and~\ref{sec:matched}. With a known radius, the threshold is $n^2r_n^{m_0}$ (Theorem~\ref{thm:simple}); with an unknown matched radius, it is $n^3r_n^{2m_0}$ (Theorem~\ref{thm:unknown}), the scale at which triangles appear. Hence, in the range $n^{-2}\ll r_n^{m_0}\ll n^{-3/2}$, the dimension is testable if the radius is known but not if it is unknown. Statistics built from triangles and cherries (paths of length two), such as the one in \cite{YY26}, are uninformative in this range. For dense graphs, in particular when $r_n$ is constant, both thresholds are exceeded and there is no gap. In the critical window $n^3r_n^{2m_0}\asymp1$, Theorem~\ref{thm:unknown}(iii) shows that the minimax risk $\mathcal R^{\mathrm{mat}}_n$ is bounded away from both $0$ and $1$. Hence no test is powerful, and the two hypotheses are partially, but not completely, distinguishable.

When the radius is only known to lie in $[\rho_n,r_0]$, Theorem~\ref{thm:interval} gives the threshold $n^3\rho_n^{2m_0}\asymp1$, which is the threshold of the density-matched pair evaluated at the smallest admissible radius $\rho_n$. The two sections differ in what the threshold refers to. In Section~\ref{sec:matched}, the radius $r_n$ is the true radius, and the matched pair is the worst case among the alternatives of the same edge density. In Section~\ref{sec:interval}, the least favourable pair sits at the lower end $\rho_n$ of the class, since smaller radii give sparser graphs that are harder to distinguish. Consequently, the price of not knowing the radius is paid only when $n^{-2}\ll\rho_n^{m_0}\ll n^{-3/2}$, where the dimension is testable if the radius is known but not if it is only known to lie in $[\rho_n,r_0]$. For constant $\rho_n$, no loss occurs: since $r_n\in[\rho_n,r_0]$, both $n^3\rho_n^{2m_0}\gg1$ and $n^2r_n^{m_0}\ge n^2\rho_n^{m_0}\gg1$ hold, so the dimension is testable whether or not the radius is known.

The test in \cite{YY26} is shown there to be powerful when the expected degree of the true model diverges, that is, when $nr_n^{m}\to\infty$ for the true model $\G_{n,r_n}(m)$. For the model of dimension $m_0$, this condition reads $nr_n^{m_0}\to\infty$. Since $n^3r_n^{2m_0}=n\,(nr_n^{m_0})^2$, it is strictly stronger than $n^3r_n^{2m_0}\to\infty$. Hence the test in \cite{YY26} does not attain the threshold $n^3r_n^{2m_0}$ and is suboptimal even when the radius is unknown.

\section{Composite hypotheses on the dimension}\label{sec:composite-results}

In this section, we consider the composite hypotheses \eqref{eq:hypcomp}, with the sets of candidate dimensions $\mathcal M_0=\{1,\dots,m_0\}$ and $\mathcal M_1=\{m\in\mathbb N:m_0<m\le M_0\}$. We state the composite versions of Theorems~\ref{thm:simple}, \ref{thm:interval} and~\ref{thm:unknown} for Cases~1, 2 and~3, respectively. The composite risks are \eqref{eq:riskcK}, \eqref{eq:riskcU} and \eqref{eq:riskcI}, and the minimax risks are \eqref{eq:minimaxcK}, \eqref{eq:minimaxcU} and \eqref{eq:minimaxcI}. In each case, the threshold is that of the \emph{boundary pair} $(m_0,m_0+1)$: the composite problem is exactly as hard as the simple problem that separates the neighbouring dimensions $m_0$ and $m_0+1$, and the remaining dimensions in the two sets do not change the threshold.

\subsection{Known radius}

\begin{theorem}[Composite testing, known radius]\label{thm:compknown}
Consider the composite hypotheses \eqref{eq:hypcomp} with a known radius $r_n$, and assume \eqref{eq:r0}. Then the following hold.
\begin{enumerate}
\item[(i)] There is a positive constant $C=C(m_0,r_0)$ such that, for every $n\ge2$, the minimax risk $\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)$ is bounded by
\[
\max\bigl\{1-Cn^2r_n^{m_0},\,0\bigr\}\le\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\le\min\Bigl\{\frac{C}{n^2r_n^{m_0}},\,1\Bigr\}.
\]
\item[(ii)] If $L_1\le n^2r_n^{m_0}\le L_2$ for constants $L_1,L_2>0$, then there exist $c\in(0,1/2)$ and $n_0$, depending only on $(m_0,r_0,L_1,L_2)$, such that for all $n\ge n_0$ the minimax risk satisfies
\[
c\le\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\le1-c.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:compknown} carries the known-radius threshold over to composite hypotheses. The least favourable pair is the boundary pair $(m_0,m_0+1)$, so the transition occurs at $n^2r_n^{m_0}\asymp1$. This threshold depends on $m_0$ only and not on $M_0$, and it coincides with the threshold of Theorem~\ref{thm:simple} for $m_1=m_0+1$. The boundary pair is the hardest because all other pairs are easier to separate. The dimensions $m<m_0$ in $H_0$ give denser graphs than $m_0$ and are easier to separate from $m_0+1$. The dimensions $m>m_0+1$ in $H_1$ give sparser graphs than $m_0+1$ and are no harder to reject by the edge density than $m_0+1$ itself. By (i), the minimax risk $\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)$ of \eqref{eq:minimaxcK} tends to $0$ if $n^2r_n^{m_0}$ diverges, and it tends to $1$ if $n^2r_n^{m_0}$ vanishes. By (ii), the minimax risk stays away from both $0$ and $1$ at the critical scale, so these two conditions are also necessary. In summary,
\begin{align*}
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\to0&\iff n^2r_n^{m_0}\gg1,\\
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\to1&\iff n^2r_n^{m_0}\ll1 .
\end{align*}
The upper bound in (i) is attained by the edge-density test $\1\{\hat p<(2r_n)^{m_0+1/2}\}$.

\subsection{Unknown radius in an interval}\label{sec:compinterval}

We now consider the composite hypotheses \eqref{eq:hypcomp} with an unknown radius in an interval (Case~2), with the risk \eqref{eq:riskcU} and the minimax risk \eqref{eq:minimaxcU}. We introduce two radius-free tests analogous to $\phi^*$ and $\phi^{**}$. Put $\tilde r_0=\frac12(2r_0)^{1/M_0}$. Then $r_0<\tilde r_0<\frac12$, and for every $m\in\mathcal M_0$ and $m_1\in\mathcal M_1$ we have $m/m_1\ge1/M_0$, so that $r_n\le r_0$ implies $r_n'=\frac12(2r_n)^{m/m_1}\le\tilde r_0$. Let $\widehat Q$ be as in Section~\ref{sec:unknown}, and put
\[
\tilde\tau=\Bigl(\frac34\Bigr)^{m_0+\frac12},\qquad s=2^{m_0}+1,\qquad
\tilde B=\{\tilde r_0\le\tfrac13\}\cup\{\hat p<\tfrac12(\tfrac23)^{M_0}\}.
\]
Define
\[
\tilde\phi^*=\1\{\widehat Q<\tilde\tau\}\,\1_{\tilde B}+\1\{\text{the graph contains an induced }K_{1,s}\}\,\1_{\tilde B^c},
\]
and
\[
\tilde\phi^{**}=\max\bigl\{\1\{\hat p<\tfrac12(2\rho_n)^{m_0}\},\ \tilde\phi^*\bigr\}.
\]
The test $\tilde\phi^{**}$ rejects $H_0$ if $\tilde\phi^{**}=1$.

\begin{theorem}[Composite testing, radius in an interval]\label{thm:compinterval}
Consider the composite hypotheses \eqref{eq:hypcomp} with an unknown radius $r_n'=r_n\in[\rho_n,r_0]$. Then the following hold.
\begin{enumerate}
\item[(i)] There is a positive constant $C=C(m_0,M_0,r_0)$ such that, for all $n\ge3$,
\[
\mathcal R^{\mathrm{int}}_n(\tilde\phi^{**};\mathcal M_0,\mathcal M_1)\le C\Bigl[\frac1{n^3\rho_n^{2m_0}}+\frac1{n^2\rho_n^{m_0}}\Bigr].
\]
\item[(ii)] Let $n_0=n_0(m_0,r_0)\ge3$ be the smallest integer with $n_0^3(2r_0)^{2m_0+2}>1$. For all $n\ge n_0$ and a positive constant $C=C(m_0)$, every test $\phi$ satisfies
\[
\mathcal R^{\mathrm{int}}_n(\phi;\mathcal M_0,\mathcal M_1)\ge1-C\bigl(n^3\rho_n^{2m_0}+n\rho_n^{m_0}\bigr).
\]
\item[(iii)] If $L_1\le n^3\rho_n^{2m_0}\le L_2$ for constants $L_1,L_2>0$, then there exist $c\in(0,1/2)$ and $n_0$, depending only on $(m_0,M_0,r_0,L_1,L_2)$, such that for all $n\ge n_0$ the minimax risk satisfies
\[
c\le\mathcal R^{\mathrm{int}}_n(\mathcal M_0,\mathcal M_1)\le1-c.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:compinterval} carries the threshold of Theorem~\ref{thm:interval} over to composite hypotheses. The least favourable pair is again $(m_0,m_0+1)$ at the smallest radius $\rho_n$, so the threshold is that of the simple interval problem with $m_1=m_0+1$, namely $n^3\rho_n^{2m_0}\asymp1$, and $M_0$ enters only through the constant $C$ in (i). By (i), the risk of $\tilde\phi^{**}$ vanishes when this quantity diverges (then also $n^2\rho_n^{m_0}=\sqrt{n\cdot n^3\rho_n^{2m_0}}\gg1$). By (ii), the minimax risk tends to $1$ when it vanishes (then also $n\rho_n^{m_0}=\sqrt{n^{-1}\cdot n^3\rho_n^{2m_0}}\ll1$), and by (iii) it stays bounded away from both $0$ and $1$ at the critical scale. Hence
\[
\mathcal R^{\mathrm{int}}_n(\mathcal M_0,\mathcal M_1)\to0\iff n^3\rho_n^{2m_0}\gg1,\qquad \mathcal R^{\mathrm{int}}_n(\mathcal M_0,\mathcal M_1)\to1\iff n^3\rho_n^{2m_0}\ll1 ,
\]
and if $n^3\rho_n^{2m_0}\asymp1$, then the minimax risk is bounded away from both $0$ and $1$ for all large $n$.

\subsection{Density-matched pairs}

We now consider the composite hypotheses \eqref{eq:hypcomp} tested on density-matched pairs (Case~3), with the risk \eqref{eq:riskcI} and the minimax risk \eqref{eq:minimaxcI}. We use the test $\tilde\phi^*$ defined in Section~\ref{sec:compinterval}, which rejects $H_0$ if $\tilde\phi^*=1$.

\begin{theorem}[Composite testing, density-matched pairs]\label{thm:compmatch}
Consider the composite hypotheses \eqref{eq:hypcomp}, and assume \eqref{eq:r0}. Let $\tilde r_0=\frac12(2r_0)^{1/M_0}$. Then the following hold.
\begin{enumerate}
\item[(i)] There is a positive constant $C=C(m_0,M_0,r_0)$ such that, for $n\ge3$, $1\le m\le M_0$ and $r\in(0,\tilde r_0]$,
\[
\PP_{m,r}(\tilde\phi^*=1)\le C\Bigl[\frac1{n^3r^{2m}}+\frac1{n^2r^{m}}\Bigr]\quad(m\in \mathcal M_0),
\]
\[
\PP_{m,r}(\tilde\phi^*=0)\le C\Bigl[\frac1{n^3r^{2m}}+\frac1{n^2r^{m}}\Bigr]\quad(m\in \mathcal M_1).
\]
\item[(ii)] There is a positive constant $C=C(m_0)$ such that, for $n\ge3$, every test satisfies
\[
\mathcal R^{\mathrm{mat}}_n(\phi;\mathcal M_0,\mathcal M_1)\ge1-C\bigl(n^3r_n^{2m_0}+nr_n^{m_0}\bigr).
\]
\item[(iii)] If $L_1\le n^3r_n^{2m_0}\le L_2$ for constants $L_1,L_2>0$, then there exist $c\in(0,1/2)$ and $n_0$, depending only on $(m_0,M_0,r_0,L_1,L_2)$, such that for all $n\ge n_0$ the minimax risk satisfies
\[
c\le \mathcal R^{\mathrm{mat}}_n(\mathcal M_0,\mathcal M_1)\le1-c.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:compmatch} carries the threshold of Theorem~\ref{thm:unknown} over to composite hypotheses. By (i), the error of $\tilde\phi^*$ at a model $(m,r)$ tends to $0$ whenever $n^3r^{2m}\gg1$, under either hypothesis. Recall that the risk $\mathcal R^{\mathrm{mat}}_n(\tilde\phi^*;\mathcal M_0,\mathcal M_1)$ is defined in \eqref{eq:riskcI} as a supremum over the pairs $(m,m_1)\in\mathcal M_0\times\mathcal M_1$. For such a pair, the models $(m,r_n)$ and $(m_1,r_n')$ have the same edge probability $(2r_n')^{m_1}=(2r_n)^{m}\ge(2r_n)^{m_0}$, because $m\le m_0$, and the bound in (i) is decreasing in the edge probability. Applying (i) to both models of each pair and taking the supremum therefore gives
\[
\mathcal R^{\mathrm{mat}}_n(\tilde\phi^*;\mathcal M_0,\mathcal M_1)\le2C\Bigl[\frac1{n^3r_n^{2m_0}}+\frac1{n^2r_n^{m_0}}\Bigr].
\]
Hence $\tilde\phi^*$ is powerful if $n^3r_n^{2m_0}\gg1$, and by (ii) every test is powerless if $n^3r_n^{2m_0}\ll1$. If $n^3r_n^{2m_0}\asymp1$, then by (iii) the minimax risk is bounded away from both $0$ and $1$. Consequently,
\[
\mathcal R^{\mathrm{mat}}_n(\mathcal M_0,\mathcal M_1)\to0\iff n^3r_n^{2m_0}\gg1,\qquad \mathcal R^{\mathrm{mat}}_n(\mathcal M_0,\mathcal M_1)\to1\iff n^3r_n^{2m_0}\ll1 .
\]
The threshold $n^3r_n^{2m_0}$ is that of the boundary pair $(m_0,m_0+1)$, as in Theorem~\ref{thm:unknown}.

\section{Proofs}\label{sec:proofs}

\emph{Proof strategy.} Every theorem has two halves, which are proved by different methods. For the lower bounds, we restrict the supremum in the risk to the boundary pair $(m_0,m_0+1)$ and use Le~Cam's identity, by which the minimax risk of a simple pair equals one minus the total variation distance between the two laws of the graph (Section~\ref{sec:prelim}). It then suffices to bound this distance from above. For a known radius (Theorem~\ref{thm:simple}, Section~\ref{sec:proofsimple}), the two graphs are sparse and their edge counts are close to Poisson by the Chen--Stein method; below the threshold both graphs are empty with high probability, and in the critical window the distance converges to $1-e^{-\lambda}$. For density-matched pairs (Theorem~\ref{thm:unknown}(iii), Section~\ref{sec:proofoverlap}), the edge counts have the same law, and the difficulty is to show that the graphs themselves remain hard to distinguish. We show that, in the critical window, the graph is a matching with probability bounded away from zero, and that the probabilities of matchings under the two models are comparable, by a local-lemma argument.

For the upper bounds, we construct explicit tests and control their errors with Chebyshev's inequality. When the radius is known, the edge density suffices. When it is unknown, the edge density cannot be calibrated, and we use instead the ratio of the triangle density to the squared edge density, whose mean is $(3/4)^m$ whatever the radius, and, for radii larger than $1/3$, induced stars, whose size is limited by the geometry (Sections~\ref{sec:proofunknown} and~\ref{sec:proofstar}). In the critical window of the interval problem, these tests are combined with a Poisson approximation of the triangle count in a subsample, which is chosen with a data-driven size that is independent of the unknown radius (Section~\ref{sec:proofinterval}). Finally, the composite results follow from the simple ones (Section~\ref{sec:proofcomposite}). The lower bounds follow because the boundary pair belongs to the composite class, and the upper bounds follow because the error bounds of the tests are monotone in the edge probability, so that they are governed by the least favourable pair, while a suitable enlargement $\tilde r_0$ of the radius keeps all pairs of the class in the range where the single-pair bounds apply.

\subsection{Preliminaries}\label{sec:prelim}

\emph{Observation and laws.} Only the graph is observed, not the positions. For a model with dimension $m$ and an arbitrary radius $r_n\in(0,1/2)$ we write $\PP_{m,r_n}$ for the law of $A$ (and for probabilities computed under it) and $\mathcal L_{m,r_n}(\cdot)$ for the law of a statistic under it.

\emph{Edge density.} Let 
\[
\hat p=\binom n2^{-1}\sum_{i<j}A_{ij}
\]
 be the edge density, so that $\binom n2\hat p$ is the number of edges; its mean and variance are given in Proposition~\ref{prop:edge} below.

\begin{lemma}[Metric]\label{lem:metric}
The function $\rho$ is a metric on $\mathbb R/\mathbb Z$ with values in $[0,1/2]$, and $d$ is a metric on $\T^m$ with values in $[0,1/2]$. For $x\in\T^m$ and $\varepsilon\in(0,1/2]$, the open ball $\{y:d(x,y)<\varepsilon\}$ has volume $(2\varepsilon)^m$.
\end{lemma}

The proof of Lemma~\ref{lem:metric} is elementary and is therefore omitted.

\begin{lemma}[Distance to a uniform point]\label{lem:uniform}
Let $x\in\T^m$ and let $Y$ be uniform on $\T^m$. Then $\rho(x_l,Y_l)$, $l=1,\dots,m$, are i.i.d.\ uniform on $[0,1/2]$, and for $r_n\in[0,1/2]$, 
\[
\PP(d(x,Y)<r_n)=\PP(d(x,Y)\le r_n)=(2r_n)^m.
\]

\end{lemma}

\begin{proposition}[Edge probability]\label{prop:edge}
Assume $0<r_n<1/2$.
\begin{enumerate}
\item[(i)] For $i\ne j$, conditionally on $X_i$, the indicator $A_{ij}$ is Bernoulli$\bigl((2r_n)^m\bigr)$.
\item[(ii)] The edge indicators $A_{ij}$, $1\le i<j\le n$, are pairwise independent. Consequently, under $\PP_{m,r_n}$, $\EE\hat p=(2r_n)^m$ and
\[
\Var(\hat p)=\frac{(2r_n)^m\bigl(1-(2r_n)^m\bigr)}{\bn}.
\]
\item[(iii)] For each pair $\{i,j\}$, $A_{ij}$ is independent of the family $\{A_{kl}:\{k,l\}\cap\{i,j\}=\emptyset\}$.
\end{enumerate}
\end{proposition}

The proof of Proposition~\ref{prop:edge} is elementary and is therefore omitted.

\emph{Total variation and the minimax risk.} For probability measures $P,Q$ on a finite set $\mathcal X$, the total variation distance is
\begin{equation}\label{eq:tv}
\TV(P,Q)=\max_{B\subseteq\mathcal X}\bigl|P(B)-Q(B)\bigr|=\frac12\sum_{a\in\mathcal X}\bigl|P(a)-Q(a)\bigr|=1-\sum_{a\in\mathcal X}\min\{P(a),Q(a)\}.
\end{equation}
For two simple hypotheses $H_0:A\sim P_0$ and $H_1:A\sim P_1$, that is, $\Theta_0=\{\theta_0\}$ and $\Theta_1=\{\theta_1\}$ in Section~\ref{sec:risk}, the suprema in the risk disappear. Writing $P_0=P_{\theta_0}$ and $P_1=P_{\theta_1}$, the risk of a test $\phi$ and the minimax risk are
\[
R(P_0,P_1,\phi)=P_0(\phi=1)+P_1(\phi=0),\qquad R(P_0,P_1)=\inf_\phi R(P_0,P_1,\phi).
\]
The following classical lemma (see, e.g., \cite{LeCam86,Tsy09}) links the minimax risk to the total variation distance.

\begin{lemma}[Le Cam]\label{lem:lecam}
For all probability laws $P_0,P_1$ on $\A_n$, $R(P_0,P_1)=1-\TV(P_0,P_1)$, and the infimum defining $R(P_0,P_1)$ is attained by the likelihood ratio test. In particular 
\[
P_0(\phi=1)+P_1(\phi=0)\ge1-\TV(P_0,P_1)
\]
 for every test $\phi$.
\end{lemma}

We also use two elementary facts. If $P,Q$ are laws on $\A_n$ and $\mathcal T:\A_n\to\mathcal S$ is any map into a set $\mathcal S$, then
\begin{equation}\label{eq:tvmarg}
\TV\bigl(P\circ \mathcal T^{-1},Q\circ \mathcal T^{-1}\bigr)\le\TV(P,Q),
\end{equation}
where $P\circ\mathcal T^{-1}$ denotes the law of $\mathcal T(A)$ when $A\sim P$, that is, $P\circ\mathcal T^{-1}(B')=P(\mathcal T(A)\in B')$ for every $B'\subseteq\mathcal S$; and, for laws $P,Q$ on $\A_n$,
\begin{equation}\label{eq:tvempty}
\TV(P,Q)\le\max\bigl\{P(\A_n\setminus\{\varnothing\}),\,Q(\A_n\setminus\{\varnothing\})\bigr\}.
\end{equation}
Indeed, let $B\subseteq\A_n$. If $\varnothing\notin B$, then $B\subseteq\A_n\setminus\{\varnothing\}$, so $P(B)\le P(\A_n\setminus\{\varnothing\})$ and $Q(B)\le Q(\A_n\setminus\{\varnothing\})$. Since $P(B)$ and $Q(B)$ are nonnegative, their difference is at most their maximum in absolute value, and therefore
\[
|P(B)-Q(B)|\le\max\{P(B),Q(B)\}\le\max\bigl\{P(\A_n\setminus\{\varnothing\}),\,Q(\A_n\setminus\{\varnothing\})\bigr\}.
\]
If $\varnothing\in B$, then $\varnothing\notin B^c$ and $|P(B)-Q(B)|=|P(B^c)-Q(B^c)|$, so the same bound applies to $B^c$. Taking the maximum over $B$ in \eqref{eq:tv} gives \eqref{eq:tvempty}.

\begin{lemma}[Poisson laws]\label{lem:poisson}
For $a,b\ge0$, 
\[
\TV(\Po(a),\Po(b))\le1-e^{-|a-b|}\le|a-b|,
\]
 and $\TV(\Po(\lambda),\Po(0))=1-e^{-\lambda}$.
\end{lemma}

\begin{lemma}[Poisson approximation of the edge count]\label{lem:chenstein}
Let $m\ge1$, $r_n\in(0,1/2)$ and $p=(2r_n)^m$. Then, under $\PP_{m,r_n}$,
\[
\TV\Bigl(\mathcal L_{m,r_n}\bigl(\bn\hat p\bigr),\Po\bigl(\bn p\bigr)\Bigr)\le4np .
\]
\end{lemma}

\begin{proof}
We use the Chen--Stein bound of \cite{AGG89} in the form of \cite[Theorem~1.A]{BHJ92}: for $W=\sum_\alpha I_\alpha$ with $\lambda=\EE W$ and neighbourhoods $B_\alpha\ni\alpha$,
\[
\TV(\mathcal L(W),\Po(\lambda))\le\frac{b_1+b_2}{\lambda}+b_3,
\]
with
\[
b_1=\sum_\alpha\sum_{\beta\in B_\alpha}\EE I_\alpha\EE I_\beta,
\ \ \ \ \ \ \ \ 
b_2=\sum_\alpha\sum_{\beta\in B_\alpha\setminus\{\alpha\}}\EE[I_\alpha I_\beta]
\]
and
\[
b_3=\sum_\alpha\EE\bigl|\EE[I_\alpha-\EE I_\alpha\mid\sigma(I_\beta:\beta\notin B_\alpha)]\bigr|.
\]
 Let the index set be the $\bn$ pairs $\alpha=\{i,j\}$, $I_\alpha=A_{ij}$, so that $W=\bn\hat p$, and let $B_\alpha$ consist of $\alpha$ and of the $2(n-2)$ pairs sharing one vertex with $\alpha$, so $|B_\alpha|=2n-3$. By Proposition~\ref{prop:edge}(iii), $I_\alpha$ is independent of $\sigma(I_\beta:\beta\notin B_\alpha)$, so $b_3=0$. By pairwise independence, $\EE[I_\alpha I_\beta]=p^{2}$ for $\beta\ne\alpha$. Thus $b_1=\bn(2n-3)p^{2}$, $b_2=\bn(2n-4)p^{2}$, and $(b_1+b_2)/\lambda=(4n-7)p\le4np$.
\end{proof}

\begin{lemma}[Matchings]\label{lem:matching}
Let $\mathcal M\subseteq\A_n$ be the set of matrices in which every vertex has degree at most one. Then 
\[
\PP_{m,r_n}(A\notin\mathcal M)\le\frac12n^3(2r_n)^{2m},
\]
 and for any two models $(m,r_n)$ and $(m',r_n')$
\[
\TV(\PP_{m,r_n},\PP_{m',r_n'})\le\TV\bigl(\mathcal L_{m,r_n}(\hat p),\mathcal L_{m',r_n'}(\hat p)\bigr)+\PP_{m,r_n}(A\notin\mathcal M)+\PP_{m',r_n'}(A\notin\mathcal M).
\]
\end{lemma}

\begin{proof}
If $A\notin\mathcal M$, some vertex $j$ has two distinct neighbours $i$ and $k$, that is, $A_{ij}=A_{jk}=1$. By pairwise independence (Proposition~\ref{prop:edge}(ii)), the expected number of such paths of length two is
\[
n\binom{n-1}2(2r_n)^{2m}\le\frac12n^3(2r_n)^{2m}.
\]
Since $\PP_{m,r_n}(A\notin\mathcal M)$ is at most this expected number, the first inequality follows.

For $k=0,1,\dots,\lfloor n/2\rfloor$, let $\mathcal M_k$ be the set of matrices in $\mathcal M$ with exactly $k$ edges; these sets partition $\mathcal M$. Since the $X_i$ are i.i.d., the law of $A$ is invariant under relabelling of the vertices, and any two matrices in $\mathcal M_k$ differ by a relabelling. Hence $\PP_{m,r_n}$ is constant on $\mathcal M_k$, and so is $\PP_{m',r_n'}$, so the difference $\PP_{m,r_n}(a)-\PP_{m',r_n'}(a)$ takes the same value, and in particular has the same sign, for all $a\in\mathcal M_k$. For real numbers of a common sign, the sum of the absolute values equals the absolute value of the sum. Since the event $\{\bn\hat p=k,\ A\in\mathcal M\}$ is the disjoint union of the events $\{A=a\}$, $a\in\mathcal M_k$, it follows that
\[
\sum_{a\in\mathcal M_k}\bigl|\PP_{m,r_n}(a)-\PP_{m',r_n'}(a)\bigr|=\bigl|\PP_{m,r_n}(\bn\hat p=k,A\in\mathcal M)-\PP_{m',r_n'}(\bn\hat p=k,A\in\mathcal M)\bigr|.
\]
Summing over $k$, we obtain
\begin{align*}
&\sum_{a\in\mathcal M}\bigl|\PP_{m,r_n}(a)-\PP_{m',r_n'}(a)\bigr|\\
&=\sum_{k=0}^{\Bigl\lfloor\frac n2\Bigr\rfloor}\bigl|\PP_{m,r_n}(\bn\hat p=k,A\in\mathcal M)-\PP_{m',r_n'}(\bn\hat p=k,A\in\mathcal M)\bigr| \\
&\le2\TV\bigl(\mathcal L_{m,r_n}(\hat p),\mathcal L_{m',r_n'}(\hat p)\bigr) +\PP_{m,r_n}(A\notin\mathcal M)+\PP_{m',r_n'}(A\notin\mathcal M),
\end{align*}
since 
\[
\PP(\bn\hat p=k,A\in\mathcal M)=\PP(\bn\hat p=k)-\PP(\bn\hat p=k,A\notin\mathcal M).
\]
 The matrices outside $\mathcal M$ contribute at most
\[
\PP_{m,r_n}(A\notin\mathcal M)+\PP_{m',r_n'}(A\notin\mathcal M)
\]
to $\sum_a|\PP_{m,r_n}(a)-\PP_{m',r_n'}(a)|$. Dividing by two and using \eqref{eq:tv} gives the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:simple}}\label{sec:proofsimple}

\begin{proof}[Proof of Theorem~\ref{thm:simple}]
Under $\PP_{m_0,r_n}$ and $\PP_{m_1,r_n}$, the edge probabilities are $(2r_n)^{m_0}$ and $(2r_n)^{m_1}$, respectively, and $(2r_n)^{m_0}\ge(2r_n)^{m_1}$. By Lemma~\ref{lem:lecam},
\[
\Rs=1-\TV(\PP_{m_0,r_n},\PP_{m_1,r_n}).
\]
Since $0\le\Rs\le1$ and $\bn\le n^2/2$, part (i) follows from the bounds
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\le\bn(2r_n)^{m_0},\qquad \TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\ge1-\frac{8}{c_1^2\bn(2r_n)^{m_0}},
\]
where $c_1=1-(2r_0)^{m_1-m_0}>0$; we prove these first.

\emph{Lower bound on $\Rs$.} In either dimension,
\[
\PP(A\ne\varnothing)=\PP(\hat p>0)\le\EE\Bigl[\bn\hat p\Bigr]\le\bn(2r_n)^{m_0}.
\]
By \eqref{eq:tvempty},
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\le\bn(2r_n)^{m_0}.
\]

\emph{Upper bound on $\Rs$.} We have
\[
(2r_n)^{m_0}-(2r_n)^{m_1}=(2r_n)^{m_0}\bigl(1-(2r_n)^{m_1-m_0}\bigr)\ge c_1(2r_n)^{m_0}
\]
by \eqref{eq:r0}. Let $t_n=\frac12\bigl[(2r_n)^{m_0}+(2r_n)^{m_1}\bigr]$ be the midpoint of the two edge probabilities. Under $\PP_{m_0,r_n}$, Chebyshev's inequality and Proposition~\ref{prop:edge}(ii) give
\[
\PP_{m_0,r_n}(\hat p<t_n)\le\frac{4(2r_n)^{m_0}\bigl(1-(2r_n)^{m_0}\bigr)}{\bn\bigl[(2r_n)^{m_0}-(2r_n)^{m_1}\bigr]^2}\le\frac{4}{c_1^2\bn(2r_n)^{m_0}},
\]
and under $\PP_{m_1,r_n}$,
\[
\PP_{m_1,r_n}(\hat p\ge t_n)\le\frac{4(2r_n)^{m_1}\bigl(1-(2r_n)^{m_1}\bigr)}{\bn\bigl[(2r_n)^{m_0}-(2r_n)^{m_1}\bigr]^2}\le\frac{4}{c_1^2\bn(2r_n)^{m_0}}
\]
as well. Hence
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\ge1-\frac{8}{c_1^2\bn(2r_n)^{m_0}}.
\]
This proves part (i).

\emph{Critical window.} Before proving part (ii), we show that $\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\to1-e^{-\lambda}$, that is, $\Rs\to e^{-\lambda}$, whenever $\bn(2r_n)^{m_0}\to\lambda\in(0,\infty)$. Part (ii) is a consequence of this limit (see the last paragraph).

Let $\bn(2r_n)^{m_0}\to\lambda\in(0,\infty)$. Then $(2r_n)^{m_0}\to0$, so $r_n\to0$ and $(2r_n)^{m_1-m_0}\to0$. Consequently
\[
\bn(2r_n)^{m_1}=\bn(2r_n)^{m_0}\,(2r_n)^{m_1-m_0}\to0,\qquad n(2r_n)^{m_0}\to0,\qquad n^3(2r_n)^{2m_0}\to0 .
\]
Write
\[
\Delta_{\mathcal L}=\TV\bigl(\mathcal L_{m_0,r_n}(\hat p),\mathcal L_{m_1,r_n}(\hat p)\bigr),\qquad
\Delta_{\mathrm{Po}}=\TV\Bigl(\Po\Bigl(\bn(2r_n)^{m_0}\Bigr),\Po\Bigl(\bn(2r_n)^{m_1}\Bigr)\Bigr)
\]
and
\[
\varepsilon_n=\Bigl|\bn(2r_n)^{m_0}-\lambda\Bigr|+\bn(2r_n)^{m_1}+8n(2r_n)^{m_0}\to0.
\]
\emph{Lower bound.} Applying \eqref{eq:tvmarg} with the map $A\mapsto\hat p$ gives
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\ge\Delta_{\mathcal L}.
\]
Since $\hat p\mapsto\bn\hat p$ is a bijection, $\Delta_{\mathcal L}$ is also the total variation distance between the laws of $\bn\hat p$ under the two models. By the triangle inequality,
\begin{align*}
\Delta_{\mathrm{Po}}\le{}&\TV\Bigl(\Po\Bigl(\bn(2r_n)^{m_0}\Bigr),\mathcal L_{m_0,r_n}\Bigl(\bn\hat p\Bigr)\Bigr)+\Delta_{\mathcal L}\\
&+\TV\Bigl(\mathcal L_{m_1,r_n}\Bigl(\bn\hat p\Bigr),\Po\Bigl(\bn(2r_n)^{m_1}\Bigr)\Bigr).
\end{align*}
By Lemma~\ref{lem:chenstein}, the first term is at most $4n(2r_n)^{m_0}$ and the last term is at most $4n(2r_n)^{m_1}\le4n(2r_n)^{m_0}$. Hence
\[
\Delta_{\mathcal L}\ge\Delta_{\mathrm{Po}}-8n(2r_n)^{m_0}.
\]
Next, by Lemma~\ref{lem:poisson}, $1-e^{-\lambda}=\TV(\Po(\lambda),\Po(0))$, and by the triangle inequality,
\begin{align*}
1-e^{-\lambda}\le{}&\TV\Bigl(\Po(\lambda),\Po\Bigl(\bn(2r_n)^{m_0}\Bigr)\Bigr)+\Delta_{\mathrm{Po}}+\TV\Bigl(\Po\Bigl(\bn(2r_n)^{m_1}\Bigr),\Po(0)\Bigr)\\
\le{}&\Bigl|\bn(2r_n)^{m_0}-\lambda\Bigr|+\Delta_{\mathrm{Po}}+\bn(2r_n)^{m_1},
\end{align*}
where the last step again uses Lemma~\ref{lem:poisson}. Thus
\[
\Delta_{\mathrm{Po}}\ge1-e^{-\lambda}-\bigl|\bn(2r_n)^{m_0}-\lambda\bigr|-\bn(2r_n)^{m_1},
\]
and by the definition of $\varepsilon_n$,
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\ge\Delta_{\mathcal L}\ge\Delta_{\mathrm{Po}}-8n(2r_n)^{m_0}\ge1-e^{-\lambda}-\varepsilon_n.
\]
\emph{Upper bound.} By Lemma~\ref{lem:matching} applied with $(m,r_n)=(m_0,r_n)$ and $(m',r_n')=(m_1,r_n)$,
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\le\Delta_{\mathcal L}+\frac12n^3(2r_n)^{2m_0}+\frac12n^3(2r_n)^{2m_1}\le\Delta_{\mathcal L}+n^3(2r_n)^{2m_0},
\]
since $(2r_n)^{m_1}\le(2r_n)^{m_0}$. As in the lower bound, $\Delta_{\mathcal L}$ is the total variation distance between the laws of $\bn\hat p$, so the triangle inequality and Lemma~\ref{lem:chenstein} give
\begin{align*}
\Delta_{\mathcal L}\le{}&\TV\Bigl(\mathcal L_{m_0,r_n}\Bigl(\bn\hat p\Bigr),\Po\Bigl(\bn(2r_n)^{m_0}\Bigr)\Bigr)+\Delta_{\mathrm{Po}}\\
&+\TV\Bigl(\Po\Bigl(\bn(2r_n)^{m_1}\Bigr),\mathcal L_{m_1,r_n}\Bigl(\bn\hat p\Bigr)\Bigr)\\
\le{}&\Delta_{\mathrm{Po}}+8n(2r_n)^{m_0}.
\end{align*}
Similarly, the triangle inequality and Lemma~\ref{lem:poisson} give
\begin{align*}
\Delta_{\mathrm{Po}}\le{}&\TV\Bigl(\Po\Bigl(\bn(2r_n)^{m_0}\Bigr),\Po(\lambda)\Bigr)+\TV(\Po(\lambda),\Po(0))\\
&+\TV\Bigl(\Po(0),\Po\Bigl(\bn(2r_n)^{m_1}\Bigr)\Bigr)\\
\le{}&\Bigl|\bn(2r_n)^{m_0}-\lambda\Bigr|+1-e^{-\lambda}+\bn(2r_n)^{m_1}.
\end{align*}
Combining the three bounds and using the definition of $\varepsilon_n$, we obtain
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\le1-e^{-\lambda}+\varepsilon_n+n^3(2r_n)^{2m_0}.
\]
Together,
\[
\TV(\PP_{m_0,r_n},\PP_{m_1,r_n})\to1-e^{-\lambda}.
\]

\emph{Consequences.} We now prove part (ii). Write $\Lambda_n=\bn(2r_n)^{m_0}$. Since $n^2/4\le\bn\le n^2/2$ for $n\ge2$, the assumption $L_1\le n^2r_n^{m_0}\le L_2$ gives $L_1'\le\Lambda_n\le L_2'$ with $L_1'=2^{m_0-2}L_1$ and $L_2'=2^{m_0-1}L_2$. Let $c=\frac12\min\{e^{-L_2'},1-e^{-L_1'}\}\in(0,1/2)$. If no $n_0$ worked, there would be $n_k\to\infty$ and radii $r_{n_k}$ with $L_1'\le\Lambda_{n_k}\le L_2'$ and $\Rs\notin[c,1-c]$ for all $k$. Passing to a subsequence, $\Lambda_{n_k}\to\lambda\in[L_1',L_2']$, and the critical-window limit gives $\Rs\to e^{-\lambda}\in[e^{-L_2'},e^{-L_1'}]\subset(c,1-c)$, a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:unknown}}\label{sec:proofunknown}

\begin{lemma}[Triangles]\label{lem:triangle}
Let $m\ge1$, $0<r_n\le1/3$, $p=(2r_n)^m$ and $\PP=\PP_{m,r_n}$.
\begin{enumerate}
\item[(i)] Three given vertices form a triangle with probability $(2r_n)^{2m}(3/4)^m$.
\item[(ii)] Triangles with at most one common vertex are independent, and two given triangles with a common edge are both present with probability $(2r_n)^{3m}(7/12)^m$.
\item[(iii)] For $n\ge3$, $\EE\hat t=(2r_n)^{2m}(3/4)^m$ and
\[
\Var(\hat t)\le\frac{1}{\binom n3}\biggl((2r_n)^{2m}\Bigl(\frac34\Bigr)^m+3(n-3)(2r_n)^{3m}\Bigl(\frac7{12}\Bigr)^m\biggr).
\]
Consequently, with $C_m=162\,(4/3)^m$,
\[
\frac{\Var(\hat t)}{(\EE\hat t)^2}\le C_m\Bigl(\frac1{n^3(2r_n)^{2m}}+\frac1{n^2(2r_n)^m}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:triangle}]
Part (i) is proved in \cite{YY26}.

(ii) Disjoint triples are functions of independent vectors. If two triples share exactly one vertex $X_i$, then conditionally on $X_i$ the two indicators are functions of disjoint sets of the remaining points, hence independent, and each has the same conditional probability as the unconditional one, because shifting by $X_i$ preserves the uniform law. So they are independent. For triples $\{i,j,k\}$ and $\{i,j,l\}$, factorize over coordinates. In one coordinate let $u$ be the position of $X_j$ relative to $X_i$, with $|u|<r_n$. The set of positions of a third point within distance $r_n$ of both is $(-r_n,r_n)\cap(u-r_n,u+r_n)$, of length $2r_n-|u|$. Hence one coordinate contributes 
\[
\int_{-r_n}^{r_n}(2r_n-|u|)^2\,du=\frac{14r_n^3}3=(2r_n)^3\cdot\frac7{12},
\]
 and the probability that both triangles are present is $(2r_n)^{3m}(7/12)^m$.

(iii) Write $t=(2r_n)^{2m}(3/4)^m$. By (ii), 
\[
\Var(T)\le\binom n3t+3(n-3)\binom n3\,(2r_n)^{3m}\Bigl(\frac7{12}\Bigr)^m
\]
: the first term bounds the variances of the indicators, and the second term counts the ordered pairs of triples sharing exactly an edge, each with covariance at most $(2r_n)^{3m}(7/12)^m$. Dividing by $\binom n3^2$ gives the bound on $\Var(\hat t)$, and dividing by $(\binom n3t)^2$ gives the relative bound
\[
\frac{\Var(T)}{(\EE T)^2}\le\frac{6\Bigl(\frac43\Bigr)^m}{n(n-1)(n-2)(2r_n)^{2m}}+\frac{18(n-3)\,\Bigl(\frac{28}{27}\Bigr)^m}{n(n-1)(n-2)\,(2r_n)^m}.
\]
For $n\ge3$ we have $n(n-1)(n-2)\ge n^3/27$ and $(n-3)/\bigl(n(n-1)(n-2)\bigr)\le n^{-2}$, so this is at most 
\[
\frac{162\Bigl(\frac43\Bigr)^m}{n^3(2r_n)^{2m}}+\frac{18\Bigl(\frac{28}{27}\Bigr)^m}{n^2(2r_n)^m}\le C_m\bigl(n^{-3}(2r_n)^{-2m}+n^{-2}(2r_n)^{-m}\bigr),
\]
 since $28/27<4/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unknown}]
\emph{(i) The test.} Throughout this proof the radii considered lie in $(0,\bar r_0]$. We assume $\bar r_0\le1/3$ here; Section~\ref{sec:proofstar} removes this assumption. Consider the hypotheses \eqref{eq:hypK}, reject $H_0$ if $\widehat Q<(3/4)^{(m_0+m_1)/2}$, and do not reject otherwise, with $\widehat Q=0$ if $\hat p=0$. Let $k=m_1-m_0\ge1$.

\emph{A good event.} Fix $(m,r_n)$ with $m\in\{m_0,m_1\}$ and $r_n\in(0,\bar r_0]$, write $t=(2r_n)^{2m}(3/4)^m$, and let $\varepsilon=1/100$ and 
\[
E=\{|\hat p-(2r_n)^m|\le\varepsilon (2r_n)^m,\ |\hat t-t|\le\varepsilon t\}.
\]
 On $E$ we have $\hat p>0$ and
\[
0.97\le\frac{1-\varepsilon}{(1+\varepsilon)^2}\le\frac{\widehat Q}{\Bigl(\frac34\Bigr)^m}\le\frac{1+\varepsilon}{(1-\varepsilon)^2}\le1.04 .
\]
The threshold $\tau=(3/4)^{(m_0+m_1)/2}$ satisfies
\begin{equation}\label{eq:tauthr}
\tau=\Bigl(\frac34\Bigr)^{m_0}\Bigl(\frac34\Bigr)^{k/2}\le0.87\Bigl(\frac34\Bigr)^{m_0},\qquad \tau=\Bigl(\frac34\Bigr)^{m_1}\Bigl(\frac43\Bigr)^{k/2}\ge1.15\Bigl(\frac34\Bigr)^{m_1},
\end{equation}
since $k\ge1$. Hence on $E$ the test makes the correct decision: it rejects $H_0$ if $m=m_1$ and does not reject $H_0$ if $m=m_0$. By Chebyshev's inequality, Proposition~\ref{prop:edge}(ii) and Lemma~\ref{lem:triangle}(iii),
\begin{align*}
\PP_{m,r_n}(E^c)&\le\varepsilon^{-2}\Bigl[\frac1{\binom n2(2r_n)^m}+C_m\bigl(n^{-3}(2r_n)^{-2m}+n^{-2}(2r_n)^{-m}\bigr)\Bigr]\\
&\le C'\bigl(n^{-3}(2r_n)^{-2m}+n^{-2}(2r_n)^{-m}\bigr).
\end{align*}
Now take $m=m_0$. Since $\phi^*=\1\{\widehat Q<\tau\}$ and $\PP_{m_0,r_n}(\{\widehat Q<\tau\}\cap E)=0$ by the definition of $E$ and \eqref{eq:tauthr},
\begin{align*}
\PP_{m_0,r_n}(\phi^*=1)&=\PP_{m_0,r_n}\bigl(\{\widehat Q<\tau\}\cap E\bigr)+\PP_{m_0,r_n}\bigl(\{\widehat Q<\tau\}\cap E^c\bigr)\\
&=\PP_{m_0,r_n}\bigl(\{\widehat Q<\tau\}\cap E^c\bigr)\le\PP_{m_0,r_n}(E^c).
\end{align*}
Together with the bound on $\PP_{m,r_n}(E^c)$, this gives the first inequality of (i). The second one follows in the same way with $m=m_1$, since $\PP_{m_1,r_n}(\{\widehat Q\ge\tau\}\cap E)=0$. No lower bound on $r_n$ is used.

\emph{(ii) The pair.} Let $r_n'=\tfrac12(2r_n)^{m_0/m_1}$. Since $r_n\le r_0$, $2r_n'=(2r_n)^{m_0/m_1}\le(2r_0)^{m_0/m_1}=2\bar r_0$, so $r_n'\in(0,\bar r_0]$, and $\PP_{m_0,r_n}$ and $\PP_{m_1,r_n'}$ have the same edge probability $(2r_n)^{m_0}$. Lemmas~\ref{lem:chenstein} and~\ref{lem:matching} are stated for arbitrary pairs of models. By Lemma~\ref{lem:matching},
\[
\TV\bigl(\PP_{m_0,r_n},\PP_{m_1,r_n'}\bigr)\le\TV\bigl(\mathcal L_{m_0,r_n}(\hat p),\mathcal L_{m_1,r_n'}(\hat p)\bigr)+\PP_{m_0,r_n}(A\notin\mathcal M)+\PP_{m_1,r_n'}(A\notin\mathcal M),
\]
and the last two terms are at most $\frac12n^3(2r_n)^{2m_0}$ and $\frac12n^3(2r_n')^{2m_1}=\frac12n^3(2r_n)^{2m_0}$. Since $\hat p\mapsto\bn\hat p$ is a bijection, the first term is the total variation distance between the laws of $\bn\hat p$. Both models have the edge probability $(2r_n)^{m_0}$, so both laws are compared with the same Poisson law $\Po\bigl(\bn(2r_n)^{m_0}\bigr)$. By the triangle inequality and Lemma~\ref{lem:chenstein},
\begin{align*}
\TV\bigl(\mathcal L_{m_0,r_n}(\hat p),\mathcal L_{m_1,r_n'}(\hat p)\bigr)\le{}&\TV\Bigl(\mathcal L_{m_0,r_n}\Bigl(\bn\hat p\Bigr),\Po\Bigl(\bn(2r_n)^{m_0}\Bigr)\Bigr)\\
&+\TV\Bigl(\Po\Bigl(\bn(2r_n)^{m_0}\Bigr),\mathcal L_{m_1,r_n'}\Bigl(\bn\hat p\Bigr)\Bigr)\\
\le{}&4n(2r_n)^{m_0}+4n(2r_n')^{m_1}=8n(2r_n)^{m_0}.
\end{align*}
Hence
\[
\TV\bigl(\PP_{m_0,r_n},\PP_{m_1,r_n'}\bigr)\le8n(2r_n)^{m_0}+n^3(2r_n)^{2m_0},
\]
and by Lemma~\ref{lem:lecam} every test satisfies 
\[
R(\PP_{m_0,r_n},\PP_{m_1,r_n'},\phi)\ge R(\PP_{m_0,r_n},\PP_{m_1,r_n'})=1-\TV\ge1-8n(2r_n)^{m_0}-n^3(2r_n)^{2m_0}.
\]
Since $n^3(2r_n)^{2m_0}=4^{m_0}n^3r_n^{2m_0}$ and $8n(2r_n)^{m_0}=2^{m_0+3}nr_n^{m_0}$, this gives (ii) with $C=\max\{4^{m_0},2^{m_0+3}\}$. Part (iii) is proved in Section~\ref{sec:proofoverlap}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:unknown}(iii)}\label{sec:proofoverlap}

We first state and prove Proposition~\ref{prop:overlap}, which is then used in the proof of Theorem~\ref{thm:unknown}(iii). The proof of the proposition uses the asymmetric Lov\'asz local lemma \cite[Lemma~5.1.1]{AS16}: if $\{E_\alpha:\alpha\in I\}$ is a finite family of events and, for each $\alpha\in I$, $\Gamma(\alpha)\subseteq I\setminus\{\alpha\}$ is a set such that $E_\alpha$ is mutually independent of the family $\{E_\beta:\beta\notin\Gamma(\alpha)\cup\{\alpha\}\}$, and
\[
\PP(E_\alpha)\le x_\alpha\prod_{\beta\in\Gamma(\alpha)}(1-x_\beta)
\]
for some $x_\alpha\in[0,1)$, then
\[
\PP\Bigl(\bigcap_{\alpha\in I}E_\alpha^c\Bigr)\ge\prod_{\alpha\in I}(1-x_\alpha).
\]
We also use the following comparison of the probabilities of matchings, where $\mathcal M$ is the set of matchings of Lemma~\ref{lem:matching} and $B(x,r)=\{y\in\mathbb T^m:d(x,y)<r\}$.

\begin{lemma}[Matching probabilities]\label{lem:matchprob}
Let $p=(2r_n)^m$ with $np\le1/2$. For every matching $a\in\mathcal M$ with $k$ edges,
\[
\bigl(p(1-2np)\bigr)^k\,\PP_{m,r_n}(A=\varnothing)\le\PP_{m,r_n}(A=a)\le\bigl(p(1+2np)\bigr)^k\,\PP_{m,r_n}(A=\varnothing).
\]
\end{lemma}

\begin{proof}
Write $\PP=\PP_{m,r_n}$. Let $\{i,j\}$ be an edge of a matching $a$, and let $a'$ be the matching obtained from $a$ by deleting this edge, so that $i$ and $j$ are isolated vertices of $a'$. We show
\[
p(1-2np)\,\PP(A=a')\le\PP(A=a)\le p(1+2np)\,\PP(A=a');
\]
the lemma follows by removing the $k$ edges one at a time, since every intermediate graph is a matching.

Let $Y=(X_v)_{v\notin\{i,j\}}$, let $E$ be the event that the graph induced on $[n]\setminus\{i,j\}$ equals the restriction of $a$ to these vertices, and let
\[
F=\bigl\{x\in\mathbb T^m:\ d(x,X_v)\ge r_n\text{ for all }v\notin\{i,j\}\bigr\}.
\]
Both $E$ and $F$ are determined by $Y$. Write $\mathrm{vol}(\cdot)$ for volume on $\mathbb T^m$. The event $\{A=a\}$ holds if and only if $E$ holds, $X_i,X_j\in F$ and $d(X_i,X_j)<r_n$; the event $\{A=a'\}$ holds if and only if $E$ holds, $X_i,X_j\in F$ and $d(X_i,X_j)\ge r_n$. We condition on $Y$. Given $Y$, the indicator $\1_E$ and the set $F$ are fixed, while $X_i$ and $X_j$ are independent of $Y$ and of each other and uniform on $\mathbb T^m$. Hence
\[
\PP(A=a\mid Y)=\1_E\int_{\mathbb T^m}\!\int_{\mathbb T^m}\1\{x\in F\}\,\1\{y\in F\}\,\1\{d(x,y)<r_n\}\,dy\,dx=\1_E\,\varphi_1(Y),
\]
where
\[
\varphi_1(Y)=\int_F\mathrm{vol}\bigl(F\cap B(x,r_n)\bigr)\,dx,
\]
since, for fixed $x\in F$, the inner integral is the volume of $F\cap B(x,r_n)$. Since $\PP(X_i\in F,\ X_j\in F\mid Y)=\mathrm{vol}(F)^2$, subtracting the event $d(X_i,X_j)<r_n$ gives
\[
\PP(A=a'\mid Y)=\1_E\bigl(\mathrm{vol}(F)^2-\varphi_1(Y)\bigr)=\1_E\,\varphi_0(Y),\qquad \varphi_0(Y)=\mathrm{vol}(F)^2-\varphi_1(Y).
\]
Taking expectations gives
\[
\PP(A=a)=\EE\bigl[\1_E\,\varphi_1(Y)\bigr],\qquad \PP(A=a')=\EE\bigl[\1_E\,\varphi_0(Y)\bigr].
\]
Since $F^c=\bigcup_{v\notin\{i,j\}}B(X_v,r_n)$ and each ball has volume $p$ by Lemma~\ref{lem:uniform}, we have $\mathrm{vol}(F^c)\le(n-2)p$. Hence $\mathrm{vol}(F)\ge1-(n-2)p\ge\frac12$, and $\varphi_1(Y)\le p\,\mathrm{vol}(F)$ because $\mathrm{vol}(B(x,r_n))=p$. Moreover, for each $v$,
\begin{align*}
\int_{\mathbb T^m}\mathrm{vol}\bigl(B(x,r_n)\cap B(X_v,r_n)\bigr)\,dx
&=\int_{\mathbb T^m}\!\int_{\mathbb T^m}\1\{z\in B(x,r_n)\}\,\1\{z\in B(X_v,r_n)\}\,dz\,dx\\
&=\int_{\mathbb T^m}\!\int_{\mathbb T^m}\1\{z\in B(x,r_n)\}\,\1\{z\in B(X_v,r_n)\}\,dx\,dz\\
&=\int_{\mathbb T^m}\1\{z\in B(X_v,r_n)\}\Bigl(\int_{\mathbb T^m}\1\{z\in B(x,r_n)\}\,dx\Bigr)dz\\
&=p^2,
\end{align*}
where the second step is Fubini's theorem, and the last step holds because $z\in B(x,r_n)$ if and only if $x\in B(z,r_n)$, so the inner integral equals $\mathrm{vol}(B(z,r_n))=p$. Since
\[
\mathrm{vol}(F\cap B(x,r_n))=p-\mathrm{vol}(B(x,r_n)\cap F^c)
\]
and, by subadditivity,
\[
\mathrm{vol}(B(x,r_n)\cap F^c)\le\sum_{v\notin\{i,j\}}\mathrm{vol}(B(x,r_n)\cap B(X_v,r_n)),
\]
integrating over $x\in F$ and then over all of $\mathbb T^m$ gives
\begin{align*}
\varphi_1(Y)&\ge p\,\mathrm{vol}(F)-\sum_{v\notin\{i,j\}}\int_{\mathbb T^m}\mathrm{vol}\bigl(B(x,r_n)\cap B(X_v,r_n)\bigr)\,dx\\
&\ge p\,\mathrm{vol}(F)-np^2\ge p(1-2np)\,\mathrm{vol}(F),
\end{align*}
where the last step uses $\mathrm{vol}(F)\ge\frac12$. Hence
\[
\varphi_1(Y)\ge p(1-2np)\mathrm{vol}(F)^2\ge p(1-2np)\varphi_0(Y).
\]
In the other direction,
\[
\varphi_0(Y)\ge\mathrm{vol}(F)(\mathrm{vol}(F)-p)\ge\mathrm{vol}(F)(1-np),
\]
so
\[
\varphi_1(Y)\le p\,\mathrm{vol}(F)\le p(1+2np)(1-np)\mathrm{vol}(F)\le p(1+2np)\varphi_0(Y),
\]
because $(1+2np)(1-np)=1+np(1-2np)\ge1$. Both bounds hold for every value of $Y$. Multiplying them by $\1_E$ and taking expectations, the identities for $\PP(A=a)$ and $\PP(A=a')$ give
\[
p(1-2np)\,\PP(A=a')\le\PP(A=a)\le p(1+2np)\,\PP(A=a'),
\]
which is the claim.
\end{proof}

The lower bound in Theorem~\ref{thm:unknown}(iii) rests on the following statement about two graphs with the same edge probability.

\begin{proposition}[Equal edge probabilities]\label{prop:overlap}
Let $L<\infty$. There are $\delta=\delta(L)>0$ and $n_0$ such that, for $n\ge n_0$, all $m,m'\ge1$ and all $r_n,r_n'\in(0,1/2)$ with $(2r_n)^m=(2r_n')^{m'}$ and $\tfrac14\le n^3(2r_n)^{2m}\le L$,
\[
R\bigl(\PP_{m,r_n},\PP_{m',r_n'}\bigr)\ge\delta .
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:overlap}]
Let $P=\PP_{m,r_n}$, $Q=\PP_{m',r_n'}$ and $p=(2r_n)^m=(2r_n')^{m'}$, so that both models have edge probability $p$ and $\frac14\le n^3p^2\le L$. Then $np\le\sqrt L\,n^{-1/2}\to0$ and $\sigma_0^2=\bn p\ge n^{1/2}/8\to\infty$. By Lemma~\ref{lem:lecam} and \eqref{eq:tv},
\[
R(P,Q)=\sum_a\min\{P(a),Q(a)\},
\]
and we bound from below the part of this sum over the set $\mathcal M_{\le K}$ of matchings with at most $K=2\sigma_0^2$ edges.

\emph{Step 1: matchings have probability bounded below.} A graph is not a matching if and only if one of the events $E_{j;ik}=\{A_{ij}=A_{jk}=1\}$ occurs, where $j$ is a vertex and $\{i,k\}$ is a pair of other vertices. We index these events by $\alpha=(j;\{i,k\})$ and write $E_\alpha=E_{j;ik}$. By Proposition~\ref{prop:edge}(ii), $\PP(E_\alpha)=p^2$. For $\alpha=(j;\{i,k\})$, let $\Gamma(\alpha)$ be the set of other indices whose vertex triple shares at least one vertex with $\{i,j,k\}$. Since $E_\alpha$ is determined by $X_i,X_j,X_k$, it is mutually independent of the family $\{E_\beta:\beta\notin\Gamma(\alpha)\cup\{\alpha\}\}$. There are at most $n^3/2$ events, and $|\Gamma(\alpha)|\le4.5\,n^2$. Since $n^2p^2\to0$, for large $n$ we have $p^2\le2p^2(1-2p^2)^{4.5n^2}$, so the condition of the Lov\'asz local lemma \cite[Lemma~5.1.1]{AS16}, stated at the beginning of this subsection, holds with $x_\alpha=2p^2$, and the lemma gives
\[
P(A\in\mathcal M)\ge(1-2p^2)^{n^3/2}\ge e^{-2n^3p^2}\ge e^{-2L}.
\]
By Proposition~\ref{prop:edge}(ii), the number of edges $\bn\hat p$ has mean $\sigma_0^2$ and variance at most $\sigma_0^2$, so Chebyshev's inequality gives
\[
P\Bigl(\bn\hat p>2\sigma_0^2\Bigr)\le\sigma_0^{-2}\le8n^{-1/2}.
\]
Hence, for large $n$,
\[
P(A\in\mathcal M_{\le K})\ge e^{-2L}-8n^{-1/2}\ge c_0:=\tfrac12e^{-2L},
\]
and the same holds for $Q$, since $Q$ has the same edge probability $p$.

\emph{Step 2: comparison on $\mathcal M_{\le K}$.} Let $x=2np$,
\[
D=\Bigl(\frac{1+x}{1-x}\Bigr)^K,\qquad\qquad \rho=\frac{P(A=\varnothing)}{Q(A=\varnothing)}.
\]
Let $a\in\mathcal M_{\le K}$ have $k\le K$ edges. Lemma~\ref{lem:matchprob}, applied to both models with the same $p$, gives
\[
P(a)\ge\bigl(p(1-x)\bigr)^kP(A=\varnothing),\qquad Q(a)\le\bigl(p(1+x)\bigr)^kQ(A=\varnothing),
\]
and the same bounds with the roles of $P$ and $Q$ exchanged. Dividing, the factor $p^k$ cancels and
\[
\rho\Bigl(\frac{1-x}{1+x}\Bigr)^k\le\frac{P(a)}{Q(a)}\le\rho\Bigl(\frac{1+x}{1-x}\Bigr)^k.
\]
Since $\frac{1+x}{1-x}\ge1$ and $k\le K$, it follows that
\[
\rho\,D^{-1}Q(a)\le P(a)\le\rho\,D\,Q(a)\qquad\text{for every }a\in\mathcal M_{\le K}.
\]
Summing $P(a)\le\rho D\,Q(a)$ and $Q(a)\le(D/\rho)\,P(a)$ over $a\in\mathcal M_{\le K}$, and using $P(\mathcal M_{\le K}),Q(\mathcal M_{\le K})\le1$ together with Step 1, we get
\[
c_0\le P(\mathcal M_{\le K})\le\rho D,\qquad c_0\le Q(\mathcal M_{\le K})\le \frac D\rho,
\]
so $c_0/D\le\rho\le D/c_0$. Therefore $P(a)\ge(c_0/D^2)\,Q(a)$ for $a\in\mathcal M_{\le K}$, so $\min\{P(a),Q(a)\}\ge(c_0/D^2)\,Q(a)$ (note that $c_0/D^2\le c_0\le\frac12$, since $D\ge1$), and
\[
R(P,Q)\ge\sum_{a\in\mathcal M_{\le K}}\min\{P(a),Q(a)\}\ge\frac{c_0}{D^2}\,Q(\mathcal M_{\le K})\ge\frac{c_0^2}{D^2}.
\]
Finally, $\log\frac{1+x}{1-x}\le3x$ for $0\le x\le\frac13$, and $K=2\sigma_0^2\le n^2p$, so
\[
D\le e^{3xK}\le e^{6n^3p^2}\le e^{6L}.
\]
Hence
\[
R(P,Q)\ge\delta:=\frac14e^{-16L}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unknown}(iii), lower bound]
Let $n^3(2r_n)^{2m_0}\le L$, where $L=L_2$. The two models $(m_0,r_n)$ and $(m_1,r_n')$ have the same edge probability $(2r_n)^{m_0}$. If $n^3(2r_n)^{2m_0}<1/4$, then $(2r_n)^{m_0}<\frac12n^{-3/2}$, and the bound $\mathcal R^{\mathrm{mat}}_n(\phi)\ge1-8n(2r_n)^{m_0}-n^3(2r_n)^{2m_0}$ from the proof of (ii) gives
\[
\mathcal R^{\mathrm{mat}}_n(\phi)\ge\frac34-\frac4{\sqrt n}\ge\frac12
\]
for $n\ge256$. Otherwise $\tfrac14\le n^3(2r_n)^{2m_0}\le L$, and by Proposition~\ref{prop:overlap} the minimax risk of testing the two models is at least $\delta(L)$, so
\[
\mathcal R^{\mathrm{mat}}_n(\phi)\ge\delta(L)
\]
for every test. Thus the lower bound in (iii) holds with $c'=\min\{1/2,\delta(L_2)\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unknown}(iii), upper bound]
Let $L_1\le n^3(2r_n)^{2m_0}\le L_2$ and recall that $(2r_n)^{m_0}=(2r_n')^{m_1}$. Then $(2r_n)^{m_0}\le\sqrt{L_2}\,n^{-3/2}\to0$, hence $r_n\to0$ and $r_n'\to0$, and for large $n$ both are at most $1/3$. Consider a model $(m,r)$ with $r\in\{r_n,r_n'\}$, $m\in\{m_0,m_1\}$ and $(2r)^m=(2r_n)^{m_0}$, and let $T$ be the number of triangles of the graph. We apply the Chen--Stein bound used in the proof of Lemma~\ref{lem:chenstein}, with index set the $\binom n3$ triples $\alpha$ of vertices, $I_\alpha=1$ if $\alpha$ is a triangle, $W=T$, and $B_\alpha$ the set of triples sharing at least one vertex with $\alpha$. By Lemma~\ref{lem:triangle}(i),
\[
p:=\EE I_\alpha=(2r_n)^{2m_0}\Bigl(\frac34\Bigr)^m\le (2r_n)^{2m_0}.
\]
Since $I_\alpha$ is a function of the positions of the three vertices of $\alpha$ only, it is independent of $\sigma(I_\beta:\beta\notin B_\alpha)$, which depends on the other vertices only, so $b_3=0$. For $b_1$, $|B_\alpha|\le2n^2$ and there are at most $n^3$ triples, so $b_1\le2n^5p^2\le2n^5(2r_n)^{4m_0}$. For $b_2$, take $\beta\in B_\alpha\setminus\{\alpha\}$. If $\alpha$ and $\beta$ share one vertex, they are independent by Lemma~\ref{lem:triangle}(ii), so $\EE[I_\alpha I_\beta]=p^2\le (2r_n)^{4m_0}$, and there are at most $2n^5$ such pairs. If they share two vertices, $\EE[I_\alpha I_\beta]=(2r_n)^{3m_0}(7/12)^m\le (2r_n)^{3m_0}$ by Lemma~\ref{lem:triangle}(ii), and there are at most $n^4$ such pairs. Hence
\[
b_1+b_2\le4n^5(2r_n)^{4m_0}+n^4(2r_n)^{3m_0}\le\frac{4L_2^2}{n}+\frac{L_2^{3/2}}{\sqrt n}.
\]
Moreover, the expected number of triangles satisfies
\[
\lambda:=\EE T=\binom n3(2r_n)^{2m_0}\Bigl(\frac34\Bigr)^m\ge\frac{n^3(2r_n)^{2m_0}}{27}\Bigl(\frac34\Bigr)^{m_1}\ge\Lambda_1:=\frac{L_1}{27}\Bigl(\frac34\Bigr)^{m_1},
\]
because $\binom n3\ge n^3/27$ for $n\ge3$, and $\lambda\le L_2/6$. Therefore, under both models,
\begin{equation}\label{eq:csT}
\TV\bigl(\mathcal L(T),\Po(\lambda)\bigr)\le\varepsilon_n:=\frac1{\Lambda_1}\Bigl(\frac{4L_2^2}{n}+\frac{L_2^{3/2}}{\sqrt n}\Bigr)\to0 ,
\end{equation}
with $\lambda=\lambda_0$ under $(m_0,r_n)$ and $\lambda=\lambda_1=\kappa\lambda_0$ under $(m_1,r_n')$, where $\kappa=(3/4)^{m_1-m_0}\in(0,1)$ because both models have the same edge probability $(2r_n)^{m_0}$.

Let $g(\lambda)=\TV(\Po(\lambda),\Po(\kappa\lambda))$. The function $g$ is continuous on $(0,\infty)$, since the Poisson probabilities are continuous in $\lambda$ and dominated by a summable sequence locally uniformly, and $g(\lambda)>0$, since the two laws differ at $0$: $e^{-\lambda}\ne e^{-\kappa\lambda}$. Since $\lambda_0\in[\Lambda_1,L_2/6]$, $\delta:=\min_{[\Lambda_1,L_2/6]}g>0$ depends only on $m_0,m_1,L_1,L_2$. Let $\mathcal L_0(T)$ and $\mathcal L_1(T)$ denote the laws of $T$ under $\PP_{m_0,r_n}$ and $\PP_{m_1,r_n'}$, respectively. Total variation does not increase under the map $A\mapsto T$ by \eqref{eq:tvmarg}, so
\[
\TV\bigl(\PP_{m_0,r_n},\PP_{m_1,r_n'}\bigr)\ge\TV\bigl(\mathcal L_0(T),\mathcal L_1(T)\bigr).
\]
By the triangle inequality and the Chen--Stein bound \eqref{eq:csT}, applied under each model,
\begin{align*}
g(\lambda_0)=\TV\bigl(\Po(\lambda_0),\Po(\lambda_1)\bigr)\le{}&\TV\bigl(\Po(\lambda_0),\mathcal L_0(T)\bigr)+\TV\bigl(\mathcal L_0(T),\mathcal L_1(T)\bigr)\\
&+\TV\bigl(\mathcal L_1(T),\Po(\lambda_1)\bigr)\\
\le{}&\TV\bigl(\mathcal L_0(T),\mathcal L_1(T)\bigr)+2\varepsilon_n.
\end{align*}
Since $\lambda_0\in[\Lambda_1,L_2/6]$, we have $g(\lambda_0)\ge\delta$, and $\varepsilon_n\to0$, so
\[
\TV\bigl(\PP_{m_0,r_n},\PP_{m_1,r_n'}\bigr)\ge g(\lambda_0)-2\varepsilon_n\ge\delta-2\varepsilon_n\ge\frac\delta2
\]
for large $n$. For this simple pair of hypotheses, the definition of the minimax risk in Section~\ref{sec:risk} together with Lemma~\ref{lem:lecam} gives
\[
\mathcal R^{\mathrm{mat}}_n=1-\TV(\PP_{m_0,r_n},\PP_{m_1,r_n'})\le1-\frac\delta2.
\]
Together with the lower bound, (iii) holds with $c=\min\{c',\delta/2\}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:unknown}(i) for $\bar r_0>1/3$}\label{sec:proofstar}

In this subsection we prove Theorem~\ref{thm:unknown}(i) for $\bar r_0>1/3$. We begin with a lemma on induced stars, which is also used in the proof of Theorem~\ref{thm:compmatch}.

\begin{lemma}[Induced stars]\label{lem:star}
Let $m\ge1$ and $r_n\in(0,1/2)$.
\begin{enumerate}
\item[(i)] If $s>2^m$, then $\G_{n,r_n}(m)$ contains no induced $K_{1,s}$, for every $n$ and every realization of the positions $X_1,\dots,X_n$.
\item[(ii)] If $2\le s\le2^m$ and $0<r_*\le r_1<1/2$, there is $c=c(m,s,r_*,r_1)\in(0,1)$ such that, for all $r_n\in[r_*,r_1]$ and $n\ge s+1$, 
\[
\PP_{m,r_n}(\text{no induced }K_{1,s})\le(1-c)^{\Bigl\lfloor\frac n{s+1}\Bigr\rfloor}.
\]

\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:star}]
(i) Let $v_0$ be a vertex with neighbours $v_1,\dots,v_s$. The metric is translation invariant, so translating all positions by $-X_{v_0}$ does not change the graph, and we may assume $X_{v_0}=0$. Each $X_{v_j}$ then has a unique representative $u_j\in(-r_n,r_n)^m$, which exists because $d(0,X_{v_j})<r_n$ and is unique because $r_n<1/2$. Divide $(-r_n,r_n)^m$ into $2^m$ half-open cubes of side $r_n$. If $u_j$ and $u_k$ lie in the same cube, then $|u_{j,c}-u_{k,c}|<r_n$ in every coordinate, hence $d(X_{v_j},X_{v_k})<r_n$ and the two neighbours are adjacent. So the neighbours of an induced star lie in distinct cubes, and $s\le2^m$.

(ii) Take distinct sign vectors $\epsilon^1,\dots,\epsilon^s\in\{\pm1\}^m$, which is possible since $s\le2^m$. Put $a=3r_n/4$ if $r_n<1/3$ and $a=1/4$ if $r_n\ge1/3$. Then $r_n/2<a<\min\{r_n,(1-r_n)/2\}$, and
\[
g(r_n)=\min\{2a-r_n,\ 1-2a-r_n,\ r_n-a\}>0
\]
is continuous in $r_n\in(0,1/2)$, so $g_*=\min_{[r_*,r_1]}g>0$. Let $\eta=g_*/4$. Split $[n]$ into $\lfloor n/(s+1)\rfloor$ disjoint blocks of $s+1$ vertices, ignoring the remaining vertices. Fix a block and label its $s+1$ vertices $v_0,v_1,\dots,v_s$; we show that, with probability at least $c$, they form an induced $K_{1,s}$ with centre $v_0$ and leaves $v_1,\dots,v_s$. Since the positions are uniform and the metric is translation invariant, the probability below does not depend on $X_{v_0}$, so we may take $X_{v_0}=0$. Let $G$ be the event that $\|X_{v_j}-a\epsilon^j\|_\infty<\eta$ for $j=1,\dots,s$, and suppose that $G$ holds, that is, $X_{v_j}=a\epsilon^j+\delta_j$ with $\|\delta_j\|_\infty<\eta$. Then $d(X_{v_0},X_{v_j})\le a+\eta<r_n$. For $j\ne k$ there is a coordinate in which $\epsilon^j,\epsilon^k$ differ, where the signed difference has absolute value in $[2a-2\eta,2a+2\eta]$, so the circle distance is at least 
\[
\min\{2a-2\eta,\,1-2a-2\eta\}\ge r_n+g_*-2\eta>r_n,
\]
since $2a-r_n\ge g(r_n)\ge g_*$, $1-2a-r_n\ge g_*$ and $2\eta<g_*$. Hence $v_0,v_1,\dots,v_s$ form an induced $K_{1,s}$ with centre $v_0$. Given $X_{v_0}=0$, the $X_{v_j}$ are independent and uniform, and each cube $\{x:\|x-a\epsilon^j\|_\infty<\eta\}$ has volume $(2\eta)^m$ since $2\eta<1$. Hence $\PP(G)=(2\eta)^{ms}=:c$, which does not depend on $r_n\in[r_*,r_1]$ because $\eta$ depends only on $g_*$. On $G$ the block forms an induced $K_{1,s}$, so this happens with probability at least $c$. The events for different blocks are independent, and an event for one block gives an induced star of the whole graph, since inducedness depends only on the $s+1$ vertices. Hence the probability that no block succeeds is at most $(1-c)^{\lfloor n/(s+1)\rfloor}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unknown}(i) for $\bar r_0>1/3$]
Let
\[
\kappa=\Bigl(\frac23\Bigr)^{m_1},\qquad s=2^{m_0}+1\le2^{m_1},\qquad r_*=\frac12\Bigl(\frac\kappa4\Bigr)^{1/m_0},\qquad k=\Bigl\lfloor\frac n2\Bigr\rfloor,
\]
and let $c$ be the constant of Lemma~\ref{lem:star}(ii) for $(m,s,r_*,r_1)=(m_1,s,r_*,\bar r_0)$. Since $\bar r_0>1/3$, the set $B$ in the definition of $\phi^*$ is $B=\{\hat p<\frac12(\frac23)^{m_1}\}=D^c$, where $D=\{\hat p\ge\kappa/2\}$. Hence
\[
\phi^*=\1\{\text{induced }K_{1,s}\}\,\1_D+\phi_Q\,\1_{D^c},\qquad \phi_Q=\1\{\widehat Q<\tau\},\qquad \tau=\Bigl(\frac34\Bigr)^{\frac{m_0+m_1}{2}};
\]
that is, on $D$ the test $\phi^*$ is the star test, and on $D^c$ it is the ratio test $\phi_Q$. Let $(m,r_n)$ be the truth and $p=(2r_n)^m$. By Hoeffding's inequality for U-statistics \cite{Hoe63} (the kernel takes values in $[0,1]$), for $u>0$,
\[
\PP(\hat p-p\ge u)\le e^{-2ku^2},\qquad \PP(\hat p-p\le-u)\le e^{-2ku^2}.
\]
Since $D$ and $D^c$ are disjoint,
\[
\PP_{m_0,r_n}(\phi^*=1)=\PP_{m_0,r_n}\bigl(D,\ \text{induced }K_{1,s}\text{ present}\bigr)+\PP_{m_0,r_n}\bigl(D^c,\ \widehat Q<\tau\bigr),
\]
\[
\PP_{m_1,r_n}(\phi^*=0)=\PP_{m_1,r_n}\bigl(D,\ \text{no induced }K_{1,s}\bigr)+\PP_{m_1,r_n}\bigl(D^c,\ \widehat Q\ge\tau\bigr).
\]
\begin{itemize}
\item If $r_n>1/3$, then $p=(2r_n)^m\ge(2/3)^m\ge \kappa$. Since $D^c=\{\hat p<\kappa/2\}\subseteq\{\hat p<p/2\}$, Hoeffding's inequality with $u=p/2$ gives
\[
\PP(D^c)\le\PP\Bigl(\hat p-p<-\frac p2\Bigr)\le e^{-kp^2/2}\le e^{-k\kappa^2/2},
\]
 and $(2r_n)^m\ge \kappa/4$ gives $r_n\ge r_*$. By Lemma~\ref{lem:star}(i) the star test never errs if $m=m_0$, and by (ii) it errs with probability at most $(1-c)^{\lfloor n/(s+1)\rfloor}$ if $m=m_1$.
\item If $r_n\le1/3$ and $(2r_n)^m<\kappa/4$, then 
\[
\PP(D)\le\PP\Bigl(\hat p-(2r_n)^m\ge\frac\kappa4\Bigr)\le e^{-k\kappa^2/8},
\]
since $\hat p\ge\kappa/2$ and $(2r_n)^m<\kappa/4$ imply $\hat p-(2r_n)^m\ge\kappa/4$, and by Hoeffding's inequality with $u=\kappa/4$. Moreover,
\[
\PP(\phi_Q\text{ errs})\le C'\bigl(n^{-3}(2r_n)^{-2m}+n^{-2}(2r_n)^{-m}\bigr)
\]
 as in the first part of the proof, because the first part of the proof uses only $r_n\le1/3$, through Lemma~\ref{lem:triangle}(i).
\item If $r_n\le1/3$ and $(2r_n)^m\ge \kappa/4$, then $r_n\ge r_*$ (as $x^{1/m_1}\ge x^{1/m_0}$ for $x<1$); the star test errs as in the first case, and $\phi_Q$ errs with probability at most $C'(n^{-3}(2r_n)^{-2m}+n^{-2}(2r_n)^{-m})$.
\end{itemize}
In all cases the error is at most
\[
C'\bigl(n^{-3}(2r_n)^{-2m}+n^{-2}(2r_n)^{-m}\bigr)+(1-c)^{\Bigl\lfloor\frac n{s+1}\Bigr\rfloor}+e^{-k\kappa^2/8}.
\]
Since $n^3(2r_n)^{2m}\le n^3$, the exponentially small terms are at most a constant times $n^{-2}\le Cn^{-2}(2r_n)^{-m}$. This gives (i) with a constant depending on $m_0,m_1,r_0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:interval}}\label{sec:proofinterval}

\begin{proof}[Proof of Theorem~\ref{thm:interval}]
The proof uses Theorem~\ref{thm:unknown} and its proof, which is why it is given after them.

(i) Write $N=\bn$. By Chebyshev's inequality and Proposition~\ref{prop:edge}(ii), under any model with edge probability $p$,
\begin{equation}\label{eq:chebp}
\PP\bigl(|\hat p-p|\ge u\bigr)\le\frac p{Nu^2},\qquad u>0.
\end{equation}
By Theorem~\ref{thm:unknown}(i) (valid for every $r_n\in(0,r_0]$), $\phi^*$ has error at most $C_1[n^{-3}p^{-2}+n^{-2}p^{-1}]$ at a model with edge probability $p$, and this bound is decreasing in $p$.

\emph{Under $H_0$.} Let $r_n\in[\rho_n,r_0]$ and $p=(2r_n)^{m_0}\ge (2\rho_n)^{m_0}$. Then 
\begin{align*}
\PP_{m_0,r_n}(\phi^{**}=1)&\le\PP\Bigl(\hat p<\frac{(2\rho_n)^{m_0}}{2}\Bigr)+\PP(\phi^*=1)\\
&\le\PP\Bigl(\hat p<\frac p2\Bigr)+C_1\bigl[n^{-3}(2\rho_n)^{-2m_0}+n^{-2}(2\rho_n)^{-m_0}\bigr],
\end{align*}
and, by Chebyshev's inequality,
\[
\PP\Bigl(\hat p<\frac p2\Bigr)\le\frac4{Np}\le\frac4{N(2\rho_n)^{m_0}}\le\frac{12}{n^2(2\rho_n)^{m_0}}\qquad(n\ge3),
\]
because $N\ge n^2/3$.

\emph{Under $H_1$.} Let $r_n\in[\rho_n,r_0]$ and $p=(2r_n)^{m_1}$. The test accepts $H_0$ only if $\hat p\ge (2\rho_n)^{m_0}/2$ and $\phi^*=0$. If $p<(2\rho_n)^{m_0}/4$, then 
\[
\PP\Bigl(\hat p\ge\frac{(2\rho_n)^{m_0}}{2}\Bigr)\le\PP\Bigl(\hat p-p\ge\frac{(2\rho_n)^{m_0}}{4}\Bigr)\le\frac{16p}{N(2\rho_n)^{2m_0}}\le\frac4{N(2\rho_n)^{m_0}}\le\frac{12}{n^2(2\rho_n)^{m_0}}.
\]
 If $p\ge (2\rho_n)^{m_0}/4$, then 
\[
\PP_{m_1,r_n}(\phi^{**}=0)\le\PP(\phi^*=0)\le C_1[16\,n^{-3}(2\rho_n)^{-2m_0}+4\,n^{-2}(2\rho_n)^{-m_0}].
\]

Adding the suprema gives (i), with a constant depending on $m_0,m_1,r_0$ only.

(ii) We prove (ii) with $C=\max\{4^{m_0},2^{m_0+3}\}$. Let $n\ge n_0$. If $(2\rho_n)^{m_0}>(2r_0)^{m_1}$, then
\[
C\,n^3\rho_n^{2m_0}\ge4^{m_0}n^3\rho_n^{2m_0}=n^3(2\rho_n)^{2m_0}>n^3(2r_0)^{2m_1}>1,
\]
so the right-hand side of (ii) is negative and the bound holds trivially. Assume now that $(2\rho_n)^{m_0}\le(2r_0)^{m_1}$. Put $r_n'=\tfrac12(2\rho_n)^{m_0/m_1}$. Then $r_n'\le r_0$, and since $2\rho_n<1$ and $m_0/m_1<1$, $r_n'\ge\rho_n$. Thus both models $(m_0,\rho_n)$ and $(m_1,r_n')$ belong to the class, and have the same edge probability $(2\rho_n)^{m_0}$. For every test, 
\[
\mathcal R^{\mathrm{int}}_n(\phi)\ge\PP_{m_0,\rho_n}(\phi=1)+\PP_{m_1,r_n'}(\phi=0)=\mathcal R^{\mathrm{mat}}_n(\phi)
\]
 for this pair, which, by the proof of Theorem~\ref{thm:unknown}(ii), is at least
\[
1-n^3(2\rho_n)^{2m_0}-8n(2\rho_n)^{m_0}\ge1-C\bigl(n^3\rho_n^{2m_0}+n\rho_n^{m_0}\bigr).
\]

(iii), lower bound. If $n^3(2\rho_n)^{2m_0}\le L_2$ then $(2\rho_n)^{m_0}\to0$, so $(2\rho_n)^{m_0}\le(2r_0)^{m_1}$ for large $n$, and 
\[
\mathcal R^{\mathrm{int}}_n(\phi)\ge\mathcal R^{\mathrm{mat}}_n(\phi)\ge c_1
\]
for the same pair by the lower bound in Theorem~\ref{thm:unknown}(iii), with $c_1=c_1(m_0,m_1,L_2)$.

(iii), upper bound. Let $L_1\le n^3(2\rho_n)^{2m_0}\le L_2$. Then $(2\rho_n)^{m_0}\le\sqrt{L_2}\,n^{-3/2}\to0$ and $n^2(2\rho_n)^{m_0}\ge\sqrt{L_1}\,n^{1/2}\to\infty$. For a model $(m,r)$ with $r\in[\rho_n,r_0]$ write $s=(2r)^m/(2\rho_n)^{m_0}$ for its edge probability relative to $(2\rho_n)^{m_0}$; under $H_0$, $s\ge1$, while under $H_1$ the value of $s$ is arbitrary. Let
\[
\kappa=\Bigl(\frac34\Bigr)^{m_1-m_0}\in(0,1),\qquad \lambda_{m}=\frac16\Bigl(\frac n4\Bigr)^3\,(2\rho_n)^{2m_0}\Bigl(\frac34\Bigr)^m,
\]
so that $\lambda_{m_1}=\kappa\lambda_{m_0}$ and $\lambda_{m_0}\in[\Lambda',\Lambda'']$ with $\Lambda'=L_1(3/4)^{m_0}/384$ and $\Lambda''=L_2/384$.

\emph{The test.} We construct a test $\psi$ whose risk is bounded away from one; this gives the upper bound in (iii). Split the vertices into $V_1=\{1,\dots,\lfloor n/2\rfloor\}$ and $V_2$, the remaining ones. The graphs induced on $V_1$ and on $V_2$ are independent, since they depend on disjoint sets of the independent positions $X_1,\dots,X_n$. Let $\hat s=\hat p_2/(2\rho_n)^{m_0}$, where $\hat p_2$ is the edge density of the graph induced on $V_2$, and let $S_n=n^{1/10}$. If $\hat s\ge1/2$, let $n'=\lfloor(n/4)\hat s^{-2/3}\rfloor\le\lfloor n/2\rfloor$ for large $n$, and let $T'$ be the number of triangles of the graph induced on the first $n'$ vertices. We define the test $\psi$ as follows:
\[
\psi=1\ \text{if }\hat s<\frac12;\qquad \psi=\phi^*\ \text{if }\hat s\ge S_n;\qquad \psi=\1\{T'=0\}\ \text{if }\frac12\le\hat s<S_n .
\]
The test $\psi$ is radius-free: besides the graph, it uses only the known quantities $(2\rho_n)^{m_0}$ and $r_0$. The choice of $n'$ makes the expected number of triangles of the subgraph asymptotically free of the unknown $s$.

\emph{Concentration of $\hat s$.} By Proposition~\ref{prop:edge}(ii) and Chebyshev's inequality, for every model and $\varepsilon\in(0,1)$,
\begin{equation}\label{eq:sconc}
\PP\bigl(|\hat s-s|>\varepsilon s\bigr)\le\frac9{\varepsilon^2n^2(2\rho_n)^{m_0}s},
\end{equation}
since $V_2$ has at least $n^2/9$ pairs. Hence this probability tends to $0$ uniformly over models with $s\ge1/4$. If $s<1/4$, then
\begin{equation}\label{eq:shalf}
\PP\Bigl(\hat s\ge\frac12\Bigr)\le\frac4{N_2(2\rho_n)^{m_0}}\to0
\end{equation}
uniformly, with $N_2$ the number of pairs in $V_2$. Indeed, $\hat s\ge\frac12$ forces $\hat s-s\ge\frac14$, and
\[
\Var(\hat s)\le\frac{s}{N_2(2\rho_n)^{m_0}}<\frac1{4N_2(2\rho_n)^{m_0}}
\]
by Proposition~\ref{prop:edge}(ii), so the bound follows from Chebyshev's inequality; it tends to $0$ because $N_2(2\rho_n)^{m_0}\ge\sqrt{L_1}\,n^{1/2}/9$.

\emph{Triangles of the subgraph.} Fix $\varepsilon\in(0,1/4)$ and a model $(m,r)$ with $s\ge1/4$, and let $E=\{|\hat s-s|\le\varepsilon s\}$. On $E\cap\{1/2\le\hat s<S_n\}$ we have $s\le2S_n$, so
\[
(2r)^m=s(2\rho_n)^{m_0}\le2S_n(2\rho_n)^{m_0}\to0
\]
and $r\le1/3$ for large $n$. Conditional on the graph on $V_2$, the graph on the first $n'$ vertices is $\mathcal G_{n',r}(m)$. The number $n'\ge(n/4)S_n^{-2/3}-1\to\infty$, and
\[
n'^3\bigl(s(2\rho_n)^{m_0}\bigr)^2=\Bigl(\frac n4\Bigr)^3(2\rho_n)^{2m_0}\Bigl(\frac s{\hat s}\Bigr)^2(1+o(1)),
\]
so that $\lambda'=\binom{n'}3\bigl(s(2\rho_n)^{m_0}\bigr)^2(3/4)^m$ satisfies $|\lambda'-\lambda_m|\le C_\varepsilon\lambda_m$ with $C_\varepsilon\to0$ as $\varepsilon\to0$, uniformly. The bounds on $b_1,b_2,b_3$ in the proof of Theorem~\ref{thm:unknown}(iii), applied with $n'$ and edge probability $s(2\rho_n)^{m_0}$, give
\[
\TV\bigl(\mathcal L(T'\mid V_2),\Po(\lambda')\bigr)\to0
\]
uniformly, because $n'^3\bigl(s(2\rho_n)^{m_0}\bigr)^2$ stays in a compact subinterval of $(0,\infty)$. Since
\[
\TV\bigl(\Po(\lambda),\Po(\lambda')\bigr)\le|\lambda-\lambda'|
\]
(Lemma~\ref{lem:poisson}), we can compare $\PP(T'=0\mid V_2)$ with $e^{-\lambda_m}$. Since $e^{-\lambda'}=\PP(\Po(\lambda')=0)$, the triangle inequality gives
\[
\bigl|\PP(T'=0\mid V_2)-e^{-\lambda_m}\bigr|\le\bigl|\PP(T'=0\mid V_2)-e^{-\lambda'}\bigr|+\bigl|e^{-\lambda'}-e^{-\lambda_m}\bigr|.
\]
Each term compares the probabilities of the single event $\{0\}$ under two laws, so it is at most their total variation distance. The first term is therefore at most $\TV(\mathcal L(T'\mid V_2),\Po(\lambda'))=o(1)$. For the second term, since $\lambda_m\le\lambda_{m_0}\le\Lambda''$,
\[
\bigl|e^{-\lambda'}-e^{-\lambda_m}\bigr|\le\TV\bigl(\Po(\lambda'),\Po(\lambda_m)\bigr)\le|\lambda'-\lambda_m|\le C_\varepsilon\lambda_m\le C_\varepsilon\Lambda''.
\]
Hence, uniformly over such models and over the possible values of $\hat s$ in $E\cap\{1/2\le\hat s<S_n\}$,
\begin{equation}\label{eq:Tzero}
\bigl|\PP(T'=0\mid V_2)-e^{-\lambda_m}\bigr|\le C'_\varepsilon+o(1),\qquad C'_\varepsilon=C_\varepsilon\Lambda''\to0\ (\varepsilon\to0).
\end{equation}

\emph{Errors.} By the definition of $\psi$, for every $r\in[\rho_n,r_0]$,
\begin{align*}
\PP_{m_0,r}(\psi=1)&=\PP_{m_0,r}\Bigl(\hat s<\frac12\Bigr)+\PP_{m_0,r}\bigl(\hat s\ge S_n,\ \phi^*=1\bigr)+\PP_{m_0,r}\Bigl(\frac12\le\hat s<S_n,\ T'=0\Bigr),\\
\PP_{m_1,r}(\psi=0)&=\PP_{m_1,r}\bigl(\hat s\ge S_n,\ \phi^*=0\bigr)+\PP_{m_1,r}\Bigl(\frac12\le\hat s<S_n,\ T'\ge1\Bigr).
\end{align*}
We bound these terms under $H_0$ and $H_1$. Let $(m_0,r)$ be a null model, so that $s\ge1$, and consider the three terms of $\PP_{m_0,r}(\psi=1)$ in turn. First, by concentration,
\[
\PP\Bigl(\hat s<\frac12\Bigr)\to0 .
\]
Second, the term $\PP(\hat s\ge S_n,\ \phi^*=1)$ tends to $0$. Indeed, if $s<S_n/2$, then $\hat s\ge S_n$ forces $\hat s>2s$, hence $|\hat s-s|>s/2$, and the concentration bound \eqref{eq:sconc} with $\varepsilon=\frac12$ gives
\[
\PP(\hat s\ge S_n)\le\frac{36}{n^2(2\rho_n)^{m_0}}\to0;
\]
and if $s\ge S_n/2$, then by Theorem~\ref{thm:unknown}(i),
\[
\PP(\phi^*=1)\le C\Bigl[\frac1{n^3(2r)^{2m_0}}+\frac1{n^2(2r)^{m_0}}\Bigr]=C\Bigl[\frac1{n^3(2\rho_n)^{2m_0}s^2}+\frac1{n^2(2\rho_n)^{m_0}s}\Bigr]\to0 .
\]
Third, since $E$ and $\{\frac12\le\hat s<S_n\}$ are determined by the graph on $V_2$, conditioning on $V_2$ gives
\begin{align*}
\PP\Bigl(\frac12\le\hat s<S_n,\ T'=0\Bigr)&\le\PP(E^c)+\EE\Bigl[\1_{E\cap\{\frac12\le\hat s<S_n\}}\,\PP(T'=0\mid V_2)\Bigr]\\
&\le\PP(E^c)+e^{-\lambda_{m_0}}+C'_\varepsilon+o(1),
\end{align*}
where the last step uses \eqref{eq:Tzero} with $m=m_0$; moreover, $\PP(E^c)\to0$ by concentration, since $s\ge1$. All these bounds depend only on $n$, $\varepsilon$ and the constants $m_0,m_1,r_0,L_1,L_2$, not on $r$. Adding them and taking the supremum over $r$ gives
\[
\sup_{r\in[\rho_n,r_0]}\PP_{m_0,r}(\psi=1)\le e^{-\lambda_{m_0}}+C'_\varepsilon+o(1).
\]
Let $(m_1,r)$ be an alternative model. If $s<1/4$, then, since $\psi=1$ whenever $\hat s<\frac12$, and by \eqref{eq:shalf},
\[
\PP(\psi=0)\le\PP\Bigl(\hat s\ge\frac12\Bigr)\to0.
\]
If $s\ge1/4$, consider the two terms of $\PP_{m_1,r}(\psi=0)$ in turn. First, $\PP(\hat s\ge S_n,\ \phi^*=0)\to0$: if $s<S_n/2$, then $\PP(\hat s\ge S_n)\to0$ by \eqref{eq:sconc} with $\varepsilon=\frac12$, as in the null case; if $s\ge S_n/2$, then $\PP(\phi^*=0)\to0$ by Theorem~\ref{thm:unknown}(i), since $(2r)^{m_1}=s(2\rho_n)^{m_0}$. Second, since $E$ and $\{\frac12\le\hat s<S_n\}$ are determined by the graph on $V_2$, conditioning on $V_2$ gives
\begin{align*}
\PP\Bigl(\frac12\le\hat s<S_n,\ T'\ge1\Bigr)&\le\PP(E^c)+\EE\Bigl[\1_{E\cap\{\frac12\le\hat s<S_n\}}\bigl(1-\PP(T'=0\mid V_2)\bigr)\Bigr]\\
&\le\PP(E^c)+1-e^{-\lambda_{m_1}}+C'_\varepsilon+o(1),
\end{align*}
where the last step uses \eqref{eq:Tzero} with $m=m_1$; moreover, $\PP(E^c)\to0$ by \eqref{eq:sconc}, uniformly over $s\ge1/4$. All these bounds are uniform in $r\in[\rho_n,r_0]$. Adding them, and using $\lambda_{m_1}=\kappa\lambda_{m_0}$, gives
\[
\sup_{r\in[\rho_n,r_0]}\PP_{m_1,r}(\psi=0)\le1-e^{-\kappa\lambda_{m_0}}+C'_\varepsilon+o(1).
\]
Adding the two suprema,
\[
\mathcal R^{\mathrm{int}}_n(\psi)\le1-\bigl(e^{-\kappa\lambda_{m_0}}-e^{-\lambda_{m_0}}\bigr)+2C'_\varepsilon+o(1).
\]
The function $\lambda\mapsto e^{-\kappa\lambda}-e^{-\lambda}$ is continuous and positive on $[\Lambda',\Lambda'']$, so it has a positive minimum $\delta$. Choosing $\varepsilon$ with $2C'_\varepsilon\le\delta/4$ gives
\[
\mathcal R^{\mathrm{int}}_n\le\mathcal R^{\mathrm{int}}_n(\psi)\le1-\frac\delta2
\]
for large $n$, which is the upper bound in (iii) with $c_2=\delta/2$. With the lower bound, (iii) holds with $c=\min\{c_1,c_2\}$.

\end{proof}

\subsection{Proofs of Theorems~\ref{thm:compknown}, \ref{thm:compinterval} and~\ref{thm:compmatch}}\label{sec:proofcomposite}

In this subsection, the risks of the simple hypotheses are written with the sets $\{m_0\}$ and $\{m_0+1\}$ shown explicitly, for example $\mathcal R^{\mathrm{sim}}_n(\{m_0\},\{m_0+1\})$.

\begin{proof}[Proof of Theorem~\ref{thm:compknown}]
Put
\[
N=\bn,\qquad c_2=\bigl(1-\sqrt{2r_0}\bigr)^2\in(0,1),\qquad \sigma=1-\sqrt{2r_n}\ge1-\sqrt{2r_0}>0,
\]
so that $\sigma^2\ge c_2$.

\emph{Upper bound in (i).} Let
\[
\phi=\1\{\hat p<(2r_n)^{m_0+1/2}\}.
\]
For $m\le m_0$, $(2r_n)^m\ge (2r_n)^{m_0}$, so
\[
(2r_n)^{m_0+1/2}\le\sqrt{2r_n}\,(2r_n)^m,\qquad (2r_n)^m-(2r_n)^{m_0+1/2}\ge(2r_n)^m\sigma.
\] By Chebyshev's inequality and Proposition~\ref{prop:edge}(ii),
\[
\PP_{m,r_n}\bigl(\hat p<(2r_n)^{m_0+1/2}\bigr)\le\frac{(2r_n)^m}{N\bigl((2r_n)^m\sigma\bigr)^2}=\frac1{N(2r_n)^m\sigma^2}\le\frac1{c_2\,N(2r_n)^{m_0}}.
\]
For $m_0<m\le M_0$, $(2r_n)^m\le(2r_n)^{m_0+1}$, so
\[
(2r_n)^{m_0+1/2}-(2r_n)^m\ge(2r_n)^{m_0+1/2}\sigma
\]
and
\[
\PP_{m,r_n}\bigl(\hat p\ge(2r_n)^{m_0+1/2}\bigr)\le\frac{(2r_n)^{m_0+1}}{N(2r_n)^{2m_0+1}\sigma^2}=\frac1{N (2r_n)^{m_0}\sigma^2}\le\frac1{c_2\,N(2r_n)^{m_0}}.
\]
Both suprema, over $m\le m_0$ in the first inequality and over $m_0<m\le M_0$ in the second, are at most $\dfrac{1}{c_2N(2r_n)^{m_0}}$. Hence the risk of $\phi$, and therefore the minimax risk, satisfies
\[
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\le\frac{2}{c_2N(2r_n)^{m_0}};
\]
the bound $\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\le1$ is trivial.

\emph{Lower bound in (i).} Restricting the suprema to the two points $m_0\in\mathcal M_0$ and $m_0+1\in\mathcal M_1$ gives
\[
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\ge\mathcal R^{\mathrm{sim}}_n(\{m_0\},\{m_0+1\})\ge1-C_1n^2r_n^{m_0}
\]
by Theorem~\ref{thm:simple}(i) with $m_1=m_0+1$, where $C_1=C_1(m_0,r_0)$ is the constant of that theorem, and $\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\ge0$. Since $N\ge n^2/4$ for $n\ge2$, the upper bound above is at most $C_2/(n^2r_n^{m_0})$ with $C_2=8/(c_2 2^{m_0})$, so (i) holds with $C=\max\{C_1,C_2\}$.

\emph{Proof of (ii).} First, we prove a critical-window limit. Let $N(2r_n)^{m_0}\to\lambda\in(0,\infty)$; we show that
\begin{equation}\label{eq:critwin}
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\to e^{-\lambda}.
\end{equation}
Then $r_n\to0$ and $n(2r_n)^{m_0}\to0$. The lower bound
\[
\mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\ge\mathcal R^{\mathrm{sim}}_n(\{m_0\},\{m_0+1\})\to e^{-\lambda}
\]
follows from the critical-window limit in the proof of Theorem~\ref{thm:simple}. For the upper bound take $\phi=\1\{\hat p=0\}$.
\begin{itemize}
\item $m=m_0$: by Lemma~\ref{lem:chenstein},
\[
\Bigl|\PP_{m_0,r_n}(\hat p=0)-e^{-N(2r_n)^{m_0}}\Bigr|\le4n(2r_n)^{m_0}.
\]
Since $n(2r_n)^{m_0}\to0$ and $e^{-N(2r_n)^{m_0}}\to e^{-\lambda}$, this gives
\[
\PP_{m_0,r_n}(\hat p=0)=e^{-\lambda}+o(1).
\]
\item $m<m_0$: put $p=(2r_n)^m$. Since $\hat p=0$ implies $|\hat p-p|= p$, Chebyshev's inequality and Proposition~\ref{prop:edge}(ii) give, uniformly in $m<m_0$,
\begin{align*}
\PP_{m,r_n}(\hat p=0)&\le\PP\bigl(|\hat p-p|\ge p\bigr)\le\frac1{N(2r_n)^m}\\
&\le\frac1{N(2r_n)^{m_0-1}}=\frac{2r_n}{N(2r_n)^{m_0}}\to0.
\end{align*}
\item $m_0<m\le M_0$: since $\{\phi=0\}=\{\hat p>0\}=\{N\hat p\ge1\}$ and $\EE[N\hat p]=N(2r_n)^m$, Markov's inequality gives, uniformly in $m$,
\[
\PP_{m,r_n}(\phi=0)\le\PP_{m,r_n}(\hat p>0)\le N(2r_n)^m\le N(2r_n)^{m_0}\cdot2r_n\to0.
\]
\end{itemize}
Hence the type I error, a supremum over $m\le m_0$, is $e^{-\lambda}+o(1)$ and the type II error is $o(1)$, so that
\[
\limsup \mathcal R^{\mathrm{sim}}_n(\mathcal M_0,\mathcal M_1)\le e^{-\lambda},
\]
and with the lower bound, \eqref{eq:critwin} follows.

Now we derive (ii). Take $c=\frac12\min\{e^{-L_2'},1-e^{-L_1'}\}$, where $L_1'=2^{m_0}L_1/4$ and $L_2'=2^{m_0-1}L_2$; since $n^2/4\le N\le n^2/2$ for $n\ge2$, $L_1\le n^2r_n^{m_0}\le L_2$ implies $L_1'\le N(2r_n)^{m_0}\le L_2'$. If no $n_0$ worked, there would be $n_k\to\infty$ with $L_1'\le N(2r_{n_k})^{m_0}\le L_2'$ and $\mathcal R^{\mathrm{sim}}_{n_k}(\mathcal M_0,\mathcal M_1)\notin[c,1-c]$ for every $k$. Passing to a further subsequence, $N(2r_{n_k})^{m_0}\to\lambda\in[L_1',L_2']$, and \eqref{eq:critwin} gives $\mathcal R^{\mathrm{sim}}_{n_k}(\mathcal M_0,\mathcal M_1)\to e^{-\lambda}\in[2c,1-2c]$. Since $[2c,1-2c]\subset(c,1-c)$, this implies $\mathcal R^{\mathrm{sim}}_{n_k}(\mathcal M_0,\mathcal M_1)\in[c,1-c]$ for all large $k$, which contradicts the choice of $(n_k)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compmatch}]
\emph{(i) The ratio test for $\tilde r_0\le1/3$.} Let $\tilde\tau=(3/4)^{m_0+1/2}$ and $\varepsilon=1/100$. Here $\tilde\phi^*=\1\{\widehat Q<\tilde\tau\}$ with $\widehat Q=0$ if $\hat p=0$; the case $\tilde r_0>1/3$ is treated later. Fix $(m,r)$ with $1\le m\le M_0$ and $r\in(0,\tilde r_0]$, write $p=(2r)^m$ and $t=(2r)^{2m}(3/4)^m$, and let
\[
E=\{|\hat p-p|\le\varepsilon p,\ |\hat t-t|\le\varepsilon t\}.
\]
On $E$, as in the proof of Theorem~\ref{thm:unknown}, $\hat p>0$ and
\[
0.97\le\frac{\widehat Q}{\bigl(\frac34\bigr)^m}\le1.04,
\]
and $\tilde\tau=0.866\,(3/4)^{m_0}$ to three digits. By Chebyshev's inequality, Proposition~\ref{prop:edge}(ii) and Lemma~\ref{lem:triangle}(iii),
\[
\PP_{m,r}(E^c)\le C'_m\bigl(n^{-3}p^{-2}+n^{-2}p^{-1}\bigr),
\]
with $C'_m$ increasing in $m$.

\emph{Type I error, $m\le m_0$.} On $E$,
\[
\widehat Q\ge0.97\,\Bigl(\frac34\Bigr)^m\ge0.97\,\Bigl(\frac34\Bigr)^{m_0}>\tilde\tau,
\]
so an error implies $E^c$, whose probability is at most
\[
C'_{m_0}\bigl(n^{-3}p^{-2}+n^{-2}p^{-1}\bigr).
\]

\emph{Type II error, $m_0<m\le M_0$.} An error means $\widehat Q\ge\tilde\tau$, so $\hat p>0$ and $\hat t\ge\tilde\tau\hat p^{\,2}$. Hence it implies either $\hat p<(1-\varepsilon)p$, which has probability at most
\[
\frac1{\varepsilon^2Np}\le\frac C{n^2p},
\]
or, if $\hat p\ge(1-\varepsilon)p$,
\[
\hat t\ge\tilde\tau\hat p^{\,2}\ge\tilde\tau(1-\varepsilon)^2p^2\ge0.98\,\tilde\tau p^2.
\]
Since $m\ge m_0+1$,
\[
t=p^2\Bigl(\frac34\Bigr)^m\le\Bigl(\frac34\Bigr)^{1/2}\tilde\tau p^2\le0.867\,\tilde\tau p^2,
\]
so that
\[
x=0.98\,\tilde\tau p^2-t\ge0.1\,\tilde\tau p^2.
\]
By Chebyshev's inequality and Lemma~\ref{lem:triangle}(iii), since $\EE\hat t=t$, the probability of the second event $\{\hat t\ge0.98\,\tilde\tau p^2\}$ is at most
\begin{align*}
\frac{\Var(\hat t)}{x^2}&\le\frac{100}{\tilde\tau^2(2r)^{4m}}\binom n3^{-1}\Bigl((2r)^{2m}\Bigl(\frac34\Bigr)^{m}+3(n-3)\,(2r)^{3m}\Bigl(\frac7{12}\Bigr)^{m}\Bigr)\\
&\le C\bigl(n^{-3}(2r)^{-2m}+n^{-2}(2r)^{-m}\bigr),
\end{align*}
with $C=C(m_0)$ independent of $m$: we used $(3/4)^m\le(3/4)^{m_0+1}$, $(7/12)^m\le(7/12)^{m_0+1}$ and $\tilde\tau^2=(3/4)^{2m_0+1}$. This gives (i) for $\tilde r_0\le1/3$.

\emph{(i) for $\tilde r_0>1/3$.} Let $\kappa=(2/3)^{M_0}$, $s=2^{m_0}+1$, which is at most $2^m$ for every $m\in\mathcal M_1$, $r_*=\kappa/8$, $k=\lfloor n/2\rfloor$, and let $c>0$ be the minimum over $m\in\mathcal M_1$ of the constants of Lemma~\ref{lem:star}(ii) for $(m,s,r_*,\tilde r_0)$. The test is: if $D=\{\hat p\ge\kappa/2\}$ holds, reject $H_0$ iff the graph contains an induced $K_{1,s}$; otherwise use the ratio test. Under $H_0$, $m\le m_0$ and $s>2^m$, so by Lemma~\ref{lem:star}(i) the star test never rejects. By Hoeffding's inequality for U-statistics \cite{Hoe63},
\[
\PP(\hat p-p\ge u)\le e^{-2ku^2},\qquad\PP(\hat p-p\le-u)\le e^{-2ku^2}
\]
for $u>0$. Let $(m,r)$ be the truth and $p=(2r)^m$.
\begin{itemize}
\item If $r>1/3$, then $p\ge(2/3)^m\ge\kappa$ for every $m\le M_0$, so
\[
\PP(D^c)\le\PP\bigl(\hat p<\tfrac p2\bigr)\le e^{-k\kappa^2/2},
\]
and $2r\ge p\ge\kappa$ gives $r\ge r_*$. For $m>m_0$ the star test errs with probability at most $(1-c)^{\lfloor n/(s+1)\rfloor}$ by Lemma~\ref{lem:star}(ii).
\item If $r\le1/3$ and $p<\kappa/4$, then
\[
\PP(D)\le\PP\bigl(\hat p-p\ge\tfrac\kappa4\bigr)\le e^{-k\kappa^2/8},
\]
and the ratio test errs, as in the first part, with probability at most $C'\bigl(n^{-3}p^{-2}+n^{-2}p^{-1}\bigr)$.
\item If $r\le1/3$ and $p\ge\kappa/4$, then $2r\ge p\ge\kappa/4$ gives $r\ge r_*$; the star test errs as in the first case, and the ratio test errs with probability at most $C'\bigl(n^{-3}p^{-2}+n^{-2}p^{-1}\bigr)$.
\end{itemize}
In all cases the error is at most
\[
C'\bigl(n^{-3}p^{-2}+n^{-2}p^{-1}\bigr)+(1-c)^{\Bigl\lfloor\frac n{s+1}\Bigr\rfloor}+e^{-k\kappa^2/2}+e^{-k\kappa^2/8}.
\]
Since $n^3p^2\le n^3$, the exponentially small terms are at most a constant times $n^{-2}\le Cn^{-2}p^{-1}$, which gives (i).

\emph{(ii) and the lower bound in (iii).} The pair $m=m_0\in\mathcal M_0$ and $m_1=m_0+1\in\mathcal M_1$ belongs to the supremum defining $\mathcal R^{\mathrm{mat}}_n(\phi;\mathcal M_0,\mathcal M_1)$, and it is the simple density-matched problem of Theorem~\ref{thm:unknown}. Hence
\[
\mathcal R^{\mathrm{mat}}_n(\phi;\mathcal M_0,\mathcal M_1)\ge\mathcal R^{\mathrm{mat}}_n(\phi;\{m_0\},\{m_0+1\}),
\]
and (ii) and the lower bound in (iii) follow from Theorem~\ref{thm:unknown}(ii) and (iii).

\emph{Upper bound in (iii).} Let $L_1\le n^3(2r_n)^{2m_0}\le L_2$, and let $K=L_1/32$. Split the vertices into $V_1=\{1,\dots,\lfloor n/2\rfloor\}$ and $V_2$, the rest, let $\hat p_2$ be the edge density of the graph induced on $V_2$, and let $S_n=n^{1/10}$. For $\hat p_2>0$, let $n'=\lfloor K^{1/3}\hat p_2^{-2/3}\rfloor$, and let $T'$ be the number of triangles of the graph induced on the first $n'$ vertices. If $\hat p_2\ge\tfrac12\sqrt{L_1}\,n^{-3/2}$, then $n'\le n/2$ for large $n$ by the choice of $K$. The test $\psi$ is defined by
\[
\psi=1\ \text{if }\hat p_2<\tfrac12\sqrt{L_1}\,n^{-3/2};\qquad \psi=\tilde\phi^*\ \text{if }\hat p_2\ge S_nn^{-3/2};\qquad \psi=\1\{T'=0\}\ \text{otherwise}.
\]

Consider a pair $(m,m_1)$ with $m\in\mathcal M_0$, $m_1\in\mathcal M_1$, and let $p=(2r_n)^m=(2r_n')^{m_1}$ be the common edge probability. Since $m\le m_0$, $p\ge (2r_n)^{m_0}\ge\sqrt{L_1}\,n^{-3/2}$. By Chebyshev's inequality,
\[
\PP\Bigl(\hat p_2<\frac12\sqrt{L_1}\,n^{-3/2}\Bigr)\to0
\]
under both models, uniformly. If $p<S_nn^{-3/2}/2$, then
\[
\PP\bigl(\hat p_2\ge S_nn^{-3/2}\bigr)\to0,
\]
and otherwise $\tilde\phi^*$ has error at most
\[
C\Bigl[\frac1{n^3p^2}+\frac1{n^2p}\Bigr]\to0
\]
under both models by Theorem~\ref{thm:compmatch}(i), since $n^3p^2\ge S_n^2/4$. In the remaining case
\[
\frac12\sqrt{L_1}\,n^{-3/2}\le\hat p_2<S_nn^{-3/2},
\]
we also have, by Chebyshev's inequality, $\hat p_2\in[(1-\varepsilon)p,(1+\varepsilon)p]$ with probability tending to $1$. Then $n'\to\infty$, the radii are at most $1/3$ for large $n$, and $n'^3p^2=K(p/\hat p_2)^2(1+o(1))$. Since $T'$ depends only on vertices in $V_1$, by Lemma~\ref{lem:triangle}(i) it has mean
\[
\binom{n'}3p^2\Bigl(\frac34\Bigr)^j=\lambda_j\Bigl(\frac p{\hat p_2}\Bigr)^2(1+o(1)),
\]
with $j=m$ or $m_1$. Hence the mean $\lambda'$ of the triangle count $T'$ of the subgraph satisfies $|\lambda'-\lambda_m|\le C_\varepsilon\lambda_m$ under the first model, and $|\lambda'-\lambda_{m_1}|\le C_\varepsilon\lambda_{m_1}$ under the second, where $\lambda_j=\frac K6(3/4)^j$ for $j=m,m_1$.

As in the proof of Theorem~\ref{thm:unknown}(iii), the Chen--Stein bound gives
\[
\TV\bigl(\mathcal L(T'\mid V_2),\Po(\lambda')\bigr)\to0
\]
uniformly. Hence, uniformly over the pairs,
\begin{align*}
\PP_{m,r_n}(\psi=1)+\PP_{m_1,r_n'}(\psi=0)&\le e^{-\lambda_m}+1-e^{-\lambda_{m_1}}+2C'_\varepsilon+o(1)\\
&\le1-\bigl(e^{-\frac34\lambda_m}-e^{-\lambda_m}\bigr)+2C'_\varepsilon+o(1),
\end{align*}
because $\lambda_{m_1}\le\frac34\lambda_m$. Here $\lambda_m\in[\frac K6(\frac34)^{m_0},\frac K8]$, on which $\lambda\mapsto e^{-3\lambda/4}-e^{-\lambda}$ has a positive minimum $\delta$. Choosing $\varepsilon$ with $2C'_\varepsilon\le\delta/4$ and taking the supremum over the pairs gives
\[
\mathcal R^{\mathrm{mat}}_n(\mathcal M_0,\mathcal M_1)\le1-\frac\delta2
\]
for large $n$. Together with the lower bound constant $c_1$, (iii) holds with $c=\min\{c_1,\delta/2\}\in(0,1/2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compinterval}]
(i) Write $N=\bn$ and $C_1=C(m_0,M_0,r_0)$ for the constant of Theorem~\ref{thm:compmatch}(i), valid for every $r\in(0,r_0]$, whose bound is decreasing in the edge probability $p=(2r)^m$. The Chebyshev bound \eqref{eq:chebp} holds under any model with edge probability $p$.

\emph{Under $H_0$.} Let $m\le m_0$ and $r\in[\rho_n,r_0]$. Then $p=(2r)^m\ge(2r)^{m_0}\ge (2\rho_n)^{m_0}$ and, by \eqref{eq:chebp} with $u=p/2$ and by Theorem~\ref{thm:compmatch}(i),
\[
\PP_{m,r}(\tilde\phi^{**}=1)\le\PP\bigl(\hat p<\tfrac{(2\rho_n)^{m_0}}{2}\bigr)+\PP(\tilde\phi^*=1)\le\frac4{Np}+C_1\bigl[n^{-3}(2\rho_n)^{-2m_0}+n^{-2}(2\rho_n)^{-m_0}\bigr],
\]
and, for $n\ge3$, because $N\ge n^2/3$,
\[
\frac4{Np}\le\frac4{N(2\rho_n)^{m_0}}\le\frac{12}{n^2(2\rho_n)^{m_0}}.
\]

\emph{Under $H_1$.} Let $m_0<m\le M_0$ and $r\in[\rho_n,r_0]$, and $p=(2r)^m$. The test accepts $H_0$ only if $\hat p\ge (2\rho_n)^{m_0}/2$ and $\tilde\phi^*=0$. If $p<(2\rho_n)^{m_0}/4$, then, by \eqref{eq:chebp} with $u=(2\rho_n)^{m_0}/4$,
\[
\PP\Bigl(\hat p\ge\frac{(2\rho_n)^{m_0}}{2}\Bigr)\le\PP\Bigl(\hat p-p\ge\frac{(2\rho_n)^{m_0}}{4}\Bigr)\le\frac{16p}{N(2\rho_n)^{2m_0}}\le\frac4{N(2\rho_n)^{m_0}}\le\frac{12}{n^2(2\rho_n)^{m_0}}.
\]
If $p\ge (2\rho_n)^{m_0}/4$, then, by Theorem~\ref{thm:compmatch}(i),
\[
\PP_{m,r}(\tilde\phi^{**}=0)\le\PP(\tilde\phi^*=0)\le C_1\bigl[16\,n^{-3}(2\rho_n)^{-2m_0}+4\,n^{-2}(2\rho_n)^{-m_0}\bigr].
\]

Adding the suprema gives (i).

(ii) We prove (ii) with $C=\max\{4^{m_0},2^{m_0+3}\}$. Let $n\ge n_0$. If $(2\rho_n)^{m_0}>(2r_0)^{m_0+1}$, then
\[
C\,n^3\rho_n^{2m_0}\ge4^{m_0}n^3\rho_n^{2m_0}=n^3(2\rho_n)^{2m_0}>n^3(2r_0)^{2m_0+2}>1,
\]
so the right-hand side of (ii) is negative and the bound holds trivially. Assume now that $(2\rho_n)^{m_0}\le(2r_0)^{m_0+1}$. Put $r'=\tfrac12(2\rho_n)^{m_0/(m_0+1)}$. Then $r'\le r_0$, and since $2\rho_n<1$ and $m_0/(m_0+1)<1$, $r'\ge\rho_n$. Thus the models $(m_0,\rho_n)$ and $(m_0+1,r')$ belong to the class, and they have the same edge probability $(2\rho_n)^{m_0}$. For every test,
\[
\mathcal R^{\mathrm{int}}_n(\phi;\mathcal M_0,\mathcal M_1)\ge\PP_{m_0,\rho_n}(\phi=1)+\PP_{m_0+1,r'}(\phi=0),
\]
and the right side is the risk of the density-matched pair, which is at least $1-n^3(2\rho_n)^{2m_0}-8n(2\rho_n)^{m_0}$ by Theorem~\ref{thm:unknown}(ii) with $m_1=m_0+1$. Since $n^3(2\rho_n)^{2m_0}=4^{m_0}n^3\rho_n^{2m_0}$ and $8n(2\rho_n)^{m_0}=2^{m_0+3}n\rho_n^{m_0}$, this gives (ii).

\textit{(iii), lower bound.} Let $L_1\le n^3\rho_n^{2m_0}\le L_2$. Then $(2\rho_n)^{m_0}\to0$, so $(2\rho_n)^{m_0}\le(2r_0)^{m_0+1}$ for large $n$, and the pair $(m_0,\rho_n)$, $(m_0+1,r')$ from the proof of (ii) is admissible: $(m_0,\rho_n)$ is a null model and $(m_0+1,r')$ is an alternative, since $\rho_n\le r'\le r_0$. It is a density-matched pair with $r_n=\rho_n$, so Theorem~\ref{thm:unknown}(iii) gives
\[
\mathcal R^{\mathrm{int}}_n(\mathcal M_0,\mathcal M_1)\ge c_1,
\]
where $c_1=c_1(m_0,m_0+1,r_0,L_1,L_2)$.

\textit{Upper bound in (iii).} The proof is similar to the proof of Theorem~\ref{thm:interval}(iii), and we omit many of the details. Let $L_1\le n^3(2\rho_n)^{2m_0}\le L_2$. We use the test $\psi$ of the proof of Theorem~\ref{thm:interval}(iii), with $\tilde\phi^*$ in place of $\phi^*$, and the same notation $V_1,V_2,\hat s,S_n,n',T'$ and
\[
\lambda_m=\frac{(n/4)^3}6(2\rho_n)^{2m_0}\Bigl(\frac34\Bigr)^m.
\]
For a model $(m,r)$ write $s=(2r)^m/(2\rho_n)^{m_0}$. For a null model, $m\in\mathcal M_0$ and $r\in[\rho_n,r_0]$, we have $(2r)^m\ge(2\rho_n)^m\ge (2\rho_n)^{m_0}$, so $s\ge1$. The concentration of $\hat s$ and the branch $\hat s\ge S_n$ are treated as there, using the pointwise bounds of Theorem~\ref{thm:compmatch}(i), which hold for every model with $m\le M_0$. In the branch $1/2\le\hat s<S_n$ the Poisson approximation of the triangle count $T'$ of the subgraph on the first $n'$ vertices is also as there; since $\lambda_m$ may be arbitrarily small for large $m$, we use the Chen--Stein bound in the form $\TV\le b_1+b_2+b_3$ (obtained from the bound of \cite[Theorem~1.A]{BHJ92} because $(1-e^{-\lambda})/\lambda\le1$), with the same bounds for $b_1,b_2,b_3$. For $m\le m_0$ we have $\lambda_m=(3/4)^{m-m_0}\lambda_{m_0}\ge\lambda_{m_0}$, and for $m>m_0$ we have $\lambda_m\le\frac34\lambda_{m_0}$. Hence, uniformly over the null models and over the alternatives,
\[
\sup\PP(\psi=1)\le e^{-\lambda_{m_0}}+C'_\varepsilon+o(1),\qquad \sup\PP(\psi=0)\le1-e^{-\frac34\lambda_{m_0}}+C'_\varepsilon+o(1),
\]
therefore
\[
\mathcal R^{\mathrm{int}}_n(\psi;\mathcal M_0,\mathcal M_1)\le1-\bigl(e^{-\frac34\lambda_{m_0}}-e^{-\lambda_{m_0}}\bigr)+2C'_\varepsilon+o(1).
\] Since $\lambda_{m_0}\in[\Lambda',\Lambda'']$ and $\lambda\mapsto e^{-3\lambda/4}-e^{-\lambda}$ is continuous and positive, it has a positive minimum $\delta$ on this interval. Taking $\varepsilon$ with $2C'_\varepsilon\le\delta/4$ gives $\mathcal R^{\mathrm{int}}_n(\mathcal M_0,\mathcal M_1)\le1-\delta/2$ for large $n$. Together with the lower bound constant $c_1$, (iii) holds with $c=\min\{c_1,\delta/2\}\in(0,1/2)$.
\end{proof}

\begin{acks}[Acknowledgments]
During the preparation of this manuscript, the author utilized Anthropic’s Claude Sonnet 5.5 to assist in elaborating on technical proofs and refining the prose. Following the use of this tool, the author thoroughly reviewed, verified, and edited the content as necessary, and assumes full responsibility for the final work.
\end{acks}

\end{document}